\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=.96in,top=.84in,bottom=.87in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathrsfs,mathtools,microtype,xcolor}
\usepackage[unicode,colorlinks,allcolors=blue!40!black,bookmarksnumbered]{hyperref}
\definecolor{colp}{HTML}{17527A}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sym}{\mathfrak S}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\pf}{\mathrm{pf}}
\newcommand{\prj}{\mathrm{pr}}
\newcommand{\Nx}{\overline N}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ZZ}{\mathbb Z_{(p)}}
\newcommand{\Symn}{\sym_n}
\hypersetup{pdftitle={Lie modules, affine flags and the Dynkin operator},pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\title{\vspace{-5mm}\textcolor{colp}{Lie modules, affine flags and the Dynkin operator}}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\begin{document}
\maketitle
\vspace{-10mm}
\begin{abstract}
We determine the vertices, sources and Green correspondents of
the indecomposable summands of the Lie module of a symmetric group
in characteristic $p$. A vertex is elementary abelian and acts freely.
At a vertex of order $q$ the labels, with multiplicity, are the
indecomposable summands of the projective part in degree $n/q$. For a nontrivial vertex the
common source is the top reduced homology of the nonempty proper affine subspaces of
the vertex, with its translation action. We obtain a one-step formula for the
decomposition on every $p$-subgroup, also over $\mathbb Z_{(p)}$.
In prime-power degree the projective-free part is indecomposable
precisely for $n=p,4,8,9$. In characteristic two the projective-free
part of $L_{16}$ has sixteen summands of five isomorphism types.
We also give a direct proof of splitting using reflected words.
The nonzero Smith factors of the Dynkin--Specht--Wever operator
on permutation lattices are one, and on signed permutation lattices
are one or two. More generally a single cycle determines the local
elementary divisors on monomial lattices over cyclotomic integers.
For every subgroup, the positive-degree integral cohomology of
the Lie lattice has square-free exponent, also with monomial twists.
\end{abstract}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{The decomposition problem}\label{sec:intro}
Let $k$ be a field of characteristic $p>0$, and put $L_n=\Lie_k(n)$
for the multilinear part of the free Lie algebra on $n$ letters.
We take $n\ge1$, working with finite-dimensional left modules
unless specified otherwise. A vertex of an indecomposable
$k\Gamma$-module is a minimal $p$-subgroup relative to which it is
projective. A source is an indecomposable module for the vertex
which induces the given module as a direct summand and occurs in
its restriction. We use the usual conjugacy conventions.
For a module $M$ write $M^{\prj}$ for its projective part and
$M^\pf$ for a complementary projective-free part.

Bryant, Danz, Erdmann and M\"uller \cite[\S\S1.2--1.3]{BDEM}
asked whether $L_{p^d}^\pf$ is always indecomposable. Assuming
indecomposability, they also asked about regular elementary
abelian vertices, the endo-permutation property of a source,
and its Dade class. Their computations in degrees $8$ and $9$
exhibit a single summand of this kind. In every prime-power
degree one such summand survives, but there can be many more
with vertices acting freely in several orbits.

\begin{thm}\label{th:main}
For $q=p^a\mid n$, let $t=n/q$ and let $E_a$ act by translation
on each of $t$ copies of the additive group $\F_p^a$.
All vertices of indecomposable summands of $L_n$ are conjugate to
one of the $E_a$. For each $a$ there is a multiplicity-preserving
bijection
\begin{equation}\label{eq:bijection}
\begin{split}
 &\{\text{indecomposable summand types of $L_n$ with vertex $E_a$}\}\\
 &\hspace{24mm}\longleftrightarrow
 \{\text{indecomposable summand types of $L_t^{\prj}$}\}.
\end{split}
\end{equation}
The entire $L_n$ is endo-$p$-permutation. At a given vertex the
source is independent of $t$ and the label in \eqref{eq:bijection}.
It is the top reduced homology of the order complex of the
nonempty proper affine subspaces of $\F_p^a$, with the translation
action. For $a=0$ take the one-dimensional trivial module.
\end{thm}

Here endo-$p$-permutation means that the endomorphism space, with
conjugation action, admits a basis permuted by a Sylow $p$-subgroup.
The source at rank $a$ is absolutely indecomposable and has dimension
\[
             s_a=\prod_{j=1}^a (p^j-1).
\]
We construct the Green correspondent by tensoring this affine
homology with the dual Steinberg module, then using the projective
label in a single induction (Theorem~\ref{th:green}).
The case $a=0$ of \eqref{eq:bijection} is the identity on projectives.
More explicitly, for a simple $k\sym_t$-module $D$, its projective
cover labels
\begin{equation}\label{eq:rank}
             \rank_k(\omega_t:D\longrightarrow D)
\end{equation}
copies, where $\omega_t$ is the Dynkin--Specht--Wever element.
Rank zero discards the label. The procedure associates a local
projector to an actual direct summand and recovers its isomorphism
class. It does not assert that the dimension of the summand equals
the dimension of its label.

\begin{cor}\label{cor:classification}
Suppose $n=p^d m$, $d\ge1$, $p\nmid m$. Then $L_n^\pf$
is indecomposable precisely under the conditions in this table.
\[
 \begin{array}{c|l}
 d=1 & m=1,2,3\quad (p\nmid m)\\
 d>1 & (p,n)=(2,4),(2,8),(3,9).
 \end{array}
\]
In particular, at $n=p^d$ there is always exactly one summand with
a transitive vertex, with multiplicity one.
\end{cor}

For example, in characteristic two the nonprojective summands for
$n=16$ are as follows. Partitions label the simple heads of the
smaller projective modules.
\[
\begin{array}{c|c|c|r}
 |E_a|&t&\text{partition}&\text{multiplicity}\\ \hline
 2&8&(6,2)&2\\
 2&8&(5,3)&1\\
 2&8&(5,2,1)&8\\
 2&8&(4,3,1)&4\\
 16&1&(1)&1
\end{array}
\]
There are no rows for vertex orders $4$ and $8$ since there
are no projectives in degrees $4$ and $2$, respectively.
Section~\ref{sec:small} proves decomposability directly.
The five types and their sixteen occurrences use the classification,
the rank formula in Section~\ref{sec:labels} and the small matrices of
Section~\ref{sec:checks}.

\paragraph{Consequences.}
The same method describes $L_n$ on \emph{every} $p$-subgroup
$T\le\Symn$. A summand at $E\le T$ is induced from the affine
homology of $E$. Its multiplicity depends only on the normalizer
index, the two sizes $n,|E|$, and the number of free elementary
abelian overgroups in $T$ one rank above $E$
(Theorem~\ref{th:marks}). The formula holds for the actual
$\ZZ T$-lattice. Weighted by dimension, the vertex distribution
is a stopping distribution on a random flag of free elementary
abelian subgroups (Section~\ref{sec:marks}). In particular, if $p\mid n$ and $u=n/p$, then
\begin{equation}\label{eq:sylow-intro}
 \dim (\Res_T L_n)^\pf =
  p^{u-1}(u-1)!\,\#\{x\in T: x\text{ has cycle type }p^u\}.
\end{equation}
This is a dimension \emph{after restriction}. It need not be the
dimension of $L_n^\pf$.

Write $L_{n,\Z}$ for the integral multilinear Lie lattice.
\begin{thm}\label{th:smith-intro}
For every subgroup $H\le\Symn$,
\[
           L_{n,\Z}^{H}=\Big(\sum_{h\in H}h\Big)L_{n,\Z}.
\]
Equivalently, the Dynkin--Specht--Wever element acts with saturated
image on every integral permutation module. On a signed permutation
module its nonzero Smith factors are $1$ and $2$. The number of
ones is the rational rank on the underlying unsigned permutation
module, and the remaining nonzero factors account for the increase
in rational rank on introducing signs.
\end{thm}
In particular the permutation rank is independent of characteristic.
This concerns an integral norm and the rank of an operator.
Invariants need not commute with reduction.
Section~\ref{sec:monomial} proves a more general rule over
cyclotomic integers. It reads all local elementary divisors
from the action of a single $n$-cycle.

The integral decomposition also gives a bound at once for
\emph{all} positive degrees. For $H\le\Symn$ and $i>0$ the
$p$-primary part of $H^i(H,L_{n,\Z})$ is killed by $p$.
Theorem~\ref{th:torsion} includes monomial twists and actions on
invariants by quotient groups. We also compute the cohomology
series on every $p$-subgroup. This uses the relative building
join \cite{SW} to pass from affine flags in one dimension to
those in the next.

\paragraph{Earlier work.}
When $p\parallel n$, the correspondence \eqref{eq:bijection}
for nonprojectives is due to Erdmann and Schocker
\cite[Theorem 2]{ES}. See also Lim and Tan \cite[Theorem 1.1]{LT}
for the periodic case, and Erdmann and Tan \cite[Theorem 3.5 and
Corollary 6.7]{ET} for the dimension after restriction to a Sylow
subgroup in that case. The nonprojective summands are in the
principal block \cite{ETB}. Bryant, Danz, Erdmann and M\"uller
\cite[Theorem 5.7 and Corollaries 5.8--5.9]{BDEM} gave a reduction
to prime powers and consequences for low valuations. The maximal
rank here agrees with the complexity calculation of Cohen, Hemmer
and Nakano \cite{CHN}.

The description of the Lie representation by partition cohomology
and the calculation of fixed points are known. See in particular
Arone and Brantner \cite[\S4 and Corollary 6.8]{AB}.
The affine homology is also classical. See Lusztig
\cite[Introduction and Chapter II]{Lu} for the affine group
representation and its history. Our use of this homology is in
defining characteristic, as a source for the symmetric group.
We use the endosplit criterion of Miller \cite[Proposition 3.3]{M}.
The comparison with modules for normalizer quotients belongs to
the setting of endo-permutation sources and slash functors.
For a blockwise correspondence with a prescribed source triple
see Biland \cite[Theorem 20]{B}. We work in one endomorphism
algebra at a time, and identify both the actual normalizer
representations and their multiplicities.

\paragraph{Method.}
We start with a short proof in degree sixteen. The general argument
tracks primitive corners through a quotient of an endomorphism
algebra. For two different complexes this works on their direct sum
if the homological degrees agree on the subgroups of a prospective
vertex. Partition flags give the local labels. Affine flags have
the right indecomposability property but the wrong degrees.
A permutation representation sphere corrects all the degrees
at once and accounts for the sign twist. We give the flag
calculations to make the convention and coefficient ring explicit.

\paragraph{What changes in this version.}
The classification and the counts are unchanged. Two questions
about the proofs led to new arguments. Can one see the comparison
in degree sixteen directly in the words of the free Lie algebra?
A reflected coefficient does this for every number of pairs
(Theorem~\ref{th:two-roots}). How much integral information is
needed to lift a map? Concentration tests over the residue field
suffice (Proposition~\ref{prop:residue-lift}).
Section~\ref{sec:checks} gives the complete small tables and
the integral matrix for a faithful cyclic character. We distinguish
the proofs used in Lean from the other proofs in the text in
Section~\ref{sec:verification}.

\section{A splitting in degree sixteen}\label{sec:small}
We give a proof which does not require the classification or any
modular decomposition matrix. Our convention for the group algebra is
\begin{equation}\label{eq:dynkin}
  L_n=k\Symn\omega_n,\qquad
  \omega_n=(1-\zeta_2)\cdots(1-\zeta_n),\qquad
  \zeta_j=(1\ j\ j-1\ \cdots\ 2).
\end{equation}
Permutations compose as functions. The empty product is $1$.
Writing a permutation as its word of images, right multiplication
by $1-\zeta_j$ brackets the prefix of length $j-1$ with the next
letter. Thus \eqref{eq:dynkin} gives the left-normed convention of
\cite[\S3]{BDEM}. The left-normed words beginning with a specified
letter form a basis over $\Z$ and over every field. They span by
antisymmetry and Jacobi, and the words beginning with that letter
in their associative expansions give an identity submatrix.
In particular the lattice is saturated in $\Z\Symn$.

\begin{lem}\label{lem:eight}
$L_8$ has a nonzero proper projective summand in characteristic two.
\end{lem}
\begin{proof}
In the permutation module on unordered pairs use its orthonormal
basis $x_{ij}=x_{ji}$. Put
\[
 w=x_{15}-x_{13}-x_{45}+x_{43},\qquad
 v=x_{12}-x_{18}-x_{32}+x_{38}.
\]
Then $\kappa=(1-(1\,4))(1-(5\,3))$ acts as
$z\mapsto\langle w,z\rangle w$. Indeed a surviving pair chooses
one entry from each transposition. Also $g=(2\,5)(3\,8)(4\,8)$
sends $w$ to $v$. The integral entry
$\langle w,\omega_8v\rangle$ equals $1$. For a direct check set
$F_0(i,j)=\langle w,x_{ij}\rangle$ and use
\begin{equation}\label{eq:entry}
 F_{r+1}(i,j)=F_r(i,j)-F_r(\zeta_{r+2}i,\zeta_{r+2}j).
\end{equation}
At $r=7$ the entries at $(1,2),(1,8),(3,2),(3,8)$ are respectively
$0,0,-1,0$.

Hence $g\kappa\omega_8$ fixes $v\ne0$. Over $\F_2$ this is a
nonnilpotent element of a finite ring. A positive power is a nonzero
idempotent $e$ in the left ideal. Right multiplication by $e$
retracts that ideal onto $k\sym_8 e$, also after extension of scalars.
For properness, consider also the permutation module on single
letters, with basis $u_i$. For $\ell(u_i)=[i=1]-[i=4]$ the row
$\ell\omega_8$ is
\[
                  (1,-7,21,-35,35,-21,7,-1)
\]
over $\Z$, by the one-letter version of \eqref{eq:entry}.
In characteristic two this is a nonzero invariant row. It kills
the image of every $a\omega_8$, since its product with $a$ is a
scalar multiple of itself and it annihilates $1-\zeta_2$.
In particular $\omega_8 e\ne\omega_8$. Equivalently, properness
also follows since $128$, the order of a Sylow $2$-subgroup,
does not divide $7!$.
\end{proof}

\begin{prop}\label{prop:16}
In characteristic two $L_{16}^\pf$ is decomposable.
\end{prop}
\begin{proof}
Let $G=\sym_{16}$ and take $E$ of order two, generated by the
product of eight disjoint transpositions. Then
$\Nx=N_G(E)/E\cong C_2^7\rtimes\sym_8$, with the base quotient
$C_2^8/\Delta C_2$.
Take the complex $C$ dual to the partition flags on sixteen
letters, with both endpoints required. Its homology is $L_{16}$ in
one degree. Keeping just the $E$-fixed flags and the corresponding
submatrices of the differential gives a complex with homology
\[
                       Y=\Ind_{\sym_8}^{\Nx} L_8
\]
in one degree. These are the familiar partition calculations
\cite{AB}, also proved in Section~\ref{sec:flags}. All signs
are trivial here.

Put $A=\End_k(L_{16})$. There is a unital $\Nx$-algebra isomorphism
\begin{equation}\label{eq:short}
        A^E/\Tr_1^E A\ \cong\ \End_k(Y),\qquad
        \Tr_1^E a=\sum_{g\in E}gag^{-1}.
\end{equation}
For clarity, apply the endosplit criterion \cite[Proposition 3.3]{M}
over $E$, which has only the two subgroups just considered.
The endomorphism complex of $C$ splits over $E$ as its homology
plus a contractible complex. Thus taking $E$-fixed chain maps
modulo homotopies, then quotienting by the trace, computes the
same vector space as first taking the termwise Brauer quotient of
the endomorphism complex and then taking homology. On flag matrices
the latter quotient retains just fixed rows and columns.
The comparison takes a chain map to its local chain map,
so it preserves products and the normalizer action.
Proposition~\ref{prop:local} below gives details valid for any $P$.

Consider the image of $A^G$ in \eqref{eq:short}. It contains
$\Tr_1^{\Nx}\End_k(Y)$. Indeed, lift an element of $\End_k(Y)$
to $a\in A^E$ and take $\Tr_E^G a=\sum_{gE\in G/E}gag^{-1}$.
The two-element $E$-orbits on $G/E$ disappear, and the fixed
cosets give the desired norm. One can write the projection and a norm preimage explicitly.
Set $Q=\Nx$ and embed $k\sym_8$ in $kQ$. As $kQ$ is free on the
right over $k\sym_8$, multiplication identifies $Y$ with
$kQ\omega_8$. With $e$ as in Lemma~\ref{lem:eight}, put
$D(y)=[1]y\cdot e$, using the identity coefficient in $kQ$. Then
\[
             (\Tr_1^Q D)(y)=\sum_{g\in Q}[g]y\cdot ge=ye.
\]
This projection fixes $e$ and does not fix $\omega_8$.
Its image is the projective summand $kQe$.

On the other hand all endomorphisms factoring through projectives
die in \eqref{eq:short}, already upon restriction to $E$ and
application of the same trace test. Thus the image is a nonzero
unital quotient of the stable endomorphism ring of $L_{16}^\pf$.
If this part were indecomposable its endomorphism ring would be
local, and no such quotient could contain a nontrivial idempotent.
\end{proof}

A different input for Lemma~\ref{lem:eight} is the computed
decomposition in \cite[\S4.6(a), (5)]{BDEM}. That display concerns
the principal block. The full list in degree eight will be used
only for the table in the introduction.

\subsection{An independent comparison in characteristic two}\label{subsec:two}
We can bypass the partition complex in \eqref{eq:short}.
The calculation works for every number of pairs. It identifies
the module before passing to its endomorphisms.

Let $m\ge1$ and let $z$ be the product of $m$ disjoint transpositions
on $2m$ letters. Write $E=\langle z\rangle$,
$N=C_{\sym_{2m}}(z)=N_{\sym_{2m}}(E)$ and $Q=N/E$.
Number the pairs and choose a first letter in each. This embeds
$\sym_m$ in $Q$ by permutations of the pairs preserving the two
sides. For a word $u$ let $C(u)$ denote its left-normed bracket,
with $C(a)=a$ on a single letter. Write $[u]v$ for the coefficient
of the associative word $u$ in $v$.

\begin{thm}\label{th:two-roots}
Over any field of characteristic two, put $M=L_{2m}$,
$A=\End_k(M)$ and $Y=kQ\omega_m=\Ind_{\sym_m}^Q L_m$.
There are $Q$-equivariant isomorphisms
\[
       M^E/(1+z)M \ \simeq\ Y,\qquad
       A^E/\Tr_1^E A\ \simeq\ \End_k(Y).
\]
The second is an isomorphism of unital $k$-algebras.
In coordinates indexed by ordered transversals $w$ of the pairs
the first map is
\begin{equation}\label{eq:mirror}
      \Psi(v)_w=[\,w\,\operatorname{rev}(zw)\,]v .
\end{equation}
\end{thm}
\begin{proof}
Let $t$ be the word of the chosen first letters in order.
Each ordered transversal is uniquely $gt$ for $g\in N$, since
the other images are determined by $z$. The map
$\iota(\bar g)=gt+zgt$ embeds $kQ$ in the word space, with
disjoint two-word supports. It intertwines left translation with
relabeling, and $\iota(\bar g\omega_m)=C(gt)+C(zgt)$.

\emph{A basis with two distinguished letters.}
Fix distinct letters $a,b$. Let $X,Y'$ be two ordered lists
partitioning the remaining letters, allowing empty lists.
Over any commutative ring the elements
\[
                       B(X,Y')=[C(aX),C(bY')]
\]
form a basis. To see spanning, split a comb starting at $a$ when
it reaches $b$. Append each remaining letter $c$ to either list by
$[[U,V],c]=[[U,c],V]+[U,[V,c]]$. For $|U|\le |X|$ the coefficient
of $aU bV$ in $B(X,Y')$ is $[X=U][Y'=V]$. In the reverse product
the first letter cannot be $a$. In the forward product $b$ cannot
occur before the second factor, and the only word starting with
the root in either comb is its defining word. This gives a unit
triangular minor.

Take $b=za$. Then $zB(X,Y')=-B(zY',zX)$. In characteristic two
an orbit of size two contributes only a transfer to the fixed
space. Thus a basis modulo transfers consists of the brackets
$[C(u),C(zu)]$ with $u$ an ordered transversal starting at $a$.
There are $2^{m-1}(m-1)!$ of them. This basis depends on the
distinguished pair, whereas \eqref{eq:mirror} does not.

\emph{Recovering the normalizer action.}
Reversal fixes each comb in characteristic two. Since
$w\,\operatorname{rev}(zw)$ is fixed by reversal followed by $z$,
$\Psi$ kills $(1+z)M$. It commutes with $N$.
For any transversal $u$, cutting the reflected word in the middle gives
\[
   [w\,\operatorname{rev}(zw)]\,C(u)C(zu)
          =([w]C(u))^2=[w]C(u).
\]
Only the prime-field coefficients of a single comb are squared.
The map on general vectors is $k$-linear, with no Frobenius twist.
The reverse product gives the other term, so
$\Psi([C(u),C(zu)])=C(u)+C(zu)$. The coordinates beginning with
$a$ recover the individual basis coefficients. This proves
injectivity on the quotient and places the image in $\iota(Y)$.
Conversely every transversal gives such a fixed bracket, including
those not starting at $a$. Their images span $\iota(Y)$.

\emph{Products and scalars.}
Put $d=1+z$, so $d^2=0$. Endomorphisms fixed by $E$ commute with
$d$ and act on $H=\ker d/\operatorname{im}d$. The identity
\[
          d(fz)+(fz)d=f+zfz=\Tr_1^E f
\]
identifies the transfers exactly with the null homotopies.
Split $M$ into representatives of $H$, the image of $d$ and a
complement of $\ker d$ carried isomorphically onto that image.
For the inclusion $i$ and projection $p$ of the representatives,
$1-ip=dh+hd$ using the inverse on the image, extended by zero.
Every endomorphism of $H$ lifts by $i(-)p$, and every $f$
commuting with $d$ differs from $ipfip$ by a null homotopy.
The action on $H$ preserves the identity, products and scalar maps.
It commutes with the normalizer independently of the splitting.
Transport it by the first isomorphism.
\end{proof}

\begin{cor}\label{cor:doubling}
In characteristic two, if $L_m$ contains a nonzero proper
projective submodule, then the complement of \emph{any} projective
direct summand of $L_{2m}$ is decomposable.
\end{cor}
\begin{proof}
The submodule splits by injectivity of projectives. Induction
gives a nonzero proper projective summand of $Y$. Its projector
is a $Q$-norm by the projective trace test. Lift a norm preimage
and transfer to $\sym_{2m}$ as in Proposition~\ref{prop:16}.
Again maps factoring through projectives vanish. For a decomposition
$M=U\oplus V$ with $V$ projective the resulting image is therefore
a unital quotient of $\End_{k\sym_{2m}}(U)$. It contains a
nontrivial idempotent, ruling out both $U=0$ and an indecomposable
$U$. At $m=8$ use Lemma~\ref{lem:eight}.
\end{proof}

\section{From an endomorphism algebra to actual summands}\label{sec:trace}
Let $\Gamma$ be a finite group and $P\le\Gamma$ a $p$-subgroup.
Write $N=N_\Gamma(P)$ and $\Nx=N/P$. For a $k\Gamma$-module $A$ the
Brauer quotient is
\[
 A(P)=A^P\Big/\sum_{Q<P}\Tr_Q^P A^Q,\qquad
 \Tr_Q^P x=\sum_{gQ\in P/Q}gx.
\]
When $\Gamma$ acts on an algebra by automorphisms the denominator
is an ideal. Write $b$ for the quotient map, also restricted to
$A^\Gamma\to A(P)^{\Nx}$. We work with $A=\End_k(M)$, with the conjugation action.
Recall the relative trace test. A map of $\Gamma$-modules is a
trace from $P$ of a $P$-map precisely when it factors through
a module induced from $P$. In one direction use the maps into
and out of $\Ind_P^\Gamma\Res_P M$ obtained by summing over
cosets and evaluating. In the other direction the identity on
an induced module is the trace of the projection to its identity
coset, so composition gives the result. Apply this to the identity
for relative projectivity, or put $P=1$ for maps through projectives.

\begin{lem}\label{lem:corner}
Suppose given an isomorphism of $\Nx$-algebras
\[
                   A(P)\simeq\End_k(Y).
\]
In any complete orthogonal primitive decomposition of $1$ in
$A^\Gamma$, retain the idempotents whose corresponding summands
have $P$ as a vertex. Their images under $b$ give the entire
projective part of $Y$ in the following sense. Each image is
primitive in $\End_{k\Nx}(Y)$ and cuts out a projective. Two such
images give isomorphic modules exactly when the original projectors
do. The sum of the remaining images cuts out a projective-free
complement.
\end{lem}

\begin{proof}
Put $I=\Tr_P^\Gamma A^P$, $J=\Tr_1^{\Nx} A(P)$.
They are ideals of the respective fixed algebras. Then
\begin{equation}\label{eq:traceimage}
                         b(I)=J.
\end{equation}
Indeed the nonfixed $P$-orbits on $\Gamma/P$ contribute proper
traces, and its fixed cosets are $N/P$. Every element to be summed
in the latter norm has a lift to $A^P$.

By the relative trace criterion, a primitive $e\in A^\Gamma$
belongs to $I$ if and only if its summand is relatively $P$-projective.
In this case it has vertex $P$ exactly when $b(e)\ne0$.
For one direction, traces from proper subgroups of $P$ vanish
under $b$ by transitivity or the fixed-coset calculation. Conversely,
write $e=\Tr_P^\Gamma x$. If $b(e)=0$ then $ex$ is a sum of proper
traces in $A^P$, so $e=\Tr_P^\Gamma(ex)$ is a sum of traces to
$\Gamma$ from proper subgroups of $P$. Sandwiching by $e$ puts the
sum in a local ring with identity $e$. Some term is a unit there,
so $e$ belongs to one of the smaller trace ideals.

Let $B=A^\Gamma$ and $D=A(P)^{\Nx}$. For $e,f\in I$ idempotent,
\[
                       eBf\longrightarrow b(e)D b(f)
\]
is onto. In fact the target lies in $J$, so use
\eqref{eq:traceimage} and sandwich a lift on both sides.
For primitive $e\in I$ with $b(e)\ne0$ the corner of $b(e)$
is therefore a quotient of the local ring $eBe$, hence local, and $b(e)\in J$ gives a projective by the
same trace criterion. To lift an isomorphism between the images,
choose lifts of a pair of inverse corner maps. Each composite is a unit in
the respective local ring, since its image is the nonzero identity
of the quotient. Isomorphisms upstairs also pass to the images.

If $e$ is primitive outside $I$, a nonzero idempotent in
$b(e)D b(e)\cap J$ would lift to $e I e$. This is a proper ideal
in a finite-dimensional local algebra and is nilpotent. There is
no such idempotent. Thus each of these corners cuts out a module
with no projective summand. Krull--Schmidt gives the assertion for
their sum and the multiplicity statement.
\end{proof}

We record the corresponding source argument. Let $X$ be
indecomposable with vertex $P$, choose $\Tr_P^\Gamma u=1_X$,
and split $1_X=\sum_i e_i$ into primitive $P$-projectors.
Some $\Tr_P^\Gamma(ue_i)$ is invertible by locality. Multiplying
$u$ on the left by its inverse gives $\Tr_P^\Gamma(ue_i)=1_X$
for that $i$. In particular $b(e_i)\ne0$ by \eqref{eq:traceimage}
and the fixed-coset calculation, since $b(1_X)\ne0$.
Thus $W=e_iX$ has full vertex in $P$. To see the induction
splitting directly, write $ue_i=ar$ with $r:X\to W$ the projection
and $a:W\to X$ the restriction of $u$. The maps
\[
  x\longmapsto\big(g\mapsto r(g^{-1}x)\big),\qquad
  f\longmapsto\sum_{gP\in\Gamma/P}g\,a(f(g))
\]
are $\Gamma$-linear in the function model
$f(gh)=h^{-1}f(g)$ for $h\in P$. Their composite on $X$ is
the identity. This locates a source in the restriction.

\subsection{Where the local algebra comes from}
Let $C$ be a bounded complex of finite $p$-permutation modules.
A $p$-permutation module admits a permuted basis upon restriction
to any $p$-subgroup. On such a basis the Brauer quotient retains
exactly the fixed basis elements. This makes the Brauer functor
on these modules compatible with tensor products, duals and
evaluation. Write $C(P)$ for the termwise quotient.

\begin{lem}\label{lem:injections}
Let $S$ be a finite $p$-group. A map of permutation $kS$-modules
is a split injection if its Brauer maps at all $Q\le S$ are
injective. Dually, surjectivity at all $Q$ gives a split surjection.
\end{lem}
\begin{proof}
Select an orbit summand $k[S/Q]$ in the domain. Its Brauer quotient
at $Q$ is the regular module of $N_S(Q)/Q$. The sum of all its
basis vectors has nonzero image. This image is a norm, so in any target orbit
$S/R$ where its component is nonzero, there is a $Q$-fixed coset
$uR$ with trivial
stabilizer in $N_S(Q)/Q$. In fact a norm on a permutation orbit
with nontrivial $p$-stabilizer vanishes. Thus $Q\le uRu^{-1}$
and $N_{uRu^{-1}}(Q)=Q$, forcing equality $Q=uRu^{-1}$.

The component to that orbit is an isomorphism. Its value at the
identity coset has nonzero augmentation on the $Q$-fixed cosets,
which form a single regular orbit of $N_S(Q)/Q$. This is also
its full augmentation, as the other $Q$-orbits contribute zero.
It is therefore onto on $S$-coinvariants, and hence onto by
nilpotence of the augmentation ideal. Now cancel this isomorphism
by row and column operations and repeat. The dual assertion
follows by duality.
\end{proof}

\begin{prop}\label{prop:local}
Fix $P$. Suppose that for each $Q\le P$, including $1$, the
homology of $C(Q)$ is concentrated in at most one degree.
Call this homology $Y_Q$, allowing zero, and put $M=Y_1$.
Then $\End_k M$ is permutation on $P$, and there is an
isomorphism of $\Nx$-algebras
\begin{equation}\label{eq:endo}
                 (\End_k M)(P)\simeq\End_k(Y_P).
\end{equation}
If the hypothesis holds for every $P$ then $M$ is
endo-$p$-permutation.
\end{prop}

\begin{proof}
This is the endosplit argument of \cite[Propositions 3.3--3.4]{M}.
We include the splitting step so that acyclic local complexes
require no added assumption. Over $P$ put $D=\Hom_k^\bullet(C,C)$
with its chain grading and composition. At $Q\le P$ its termwise
quotient is the endomorphism complex of $C(Q)$. By the field
K\"unneth formula this has homology confined to degree zero.
If the highest nonzero term of $D$ has positive degree, its
outgoing differential is injective on every such quotient.
Lemma~\ref{lem:injections} splits off a contractible pair.
Summands of permutation modules over a $p$-group are permutation,
by Krull--Schmidt and indecomposability of each transitive
permutation module (its space of coinvariants has dimension one).
Thus the process continues. Deal dually with the lowest negative
degree. This splits $D$ over $P$ into $H_0(D)=\End_k M$ and a
contractible complex.

We detail the algebra assertion. For every $H\le P$ the natural
map $H_0(D^H)\to H_0(D)^H$ is an isomorphism by the splitting.
It respects products and commutes with relative traces. The map
$H_0(D^P)\to H_0(D(P))$ is multiplicative. It gives an isomorphism
$H_0(D)(P)\to H_0(D(P))$ on passing to the quotient.
Indeed, one can check bijectivity on the direct sum of the homology complex
and the contractible complex, since an additive functor preserves
a contracting homotopy. The splitting need not be multiplicative.
Finally $D(P)$ is the endomorphism complex of $C(P)$ compatibly with
composition. Its zeroth homology over the field is $\End_k(Y_P)$.
The comparison is independent of a splitting and natural for
$N$. More precisely it is induced on $P$-equivariant chain maps
by the termwise Brauer functor. It therefore takes a projector
given on complexes to the corresponding local projector.
\end{proof}

\paragraph{A filtered proof of the splitting.}
Here is the alternative used in the formal comparison.
It avoids successive choices of complements in the chain groups.
On the full matrix space, with differential matrix $d$ of degree
$-1$, write
\[
 D_s x=dx+sxd,\qquad s=\pm1,\qquad D_sD_{-s}=0 .
\]
Let $L_j$ retain the entries of shift at most $j$. An entry from
degree $i$ to degree $i+r$ has shift $r$.

We first recall a lifting device. Suppose $P$ permutes a basis
of $V$, and $A,B$ are $P$-endomorphisms with $B^2=B$ and $BA=A$.
If at every $Q\le P$ the image of $B(Q)$ lies in that of $A(Q)$,
then $AT=B$ for a $P$-map $T$. Indeed, for $x\in V^Q$ solve
$Ay=Bx$ with $y\in V^Q$ first modulo proper traces. The error
lies in the image of $B$. Hence it is a sum of proper traces
of vectors $Bu$, by applying $B$ to the error once more.
Induction on $|Q|$ lifts each $Bu$ at its smaller stabilizing
subgroup, so the traces of the lifts correct $y$. Now solve
for one basis vector per orbit at its stabilizer and extend by
translation.

For both signs, construct $P$-equivariant primitives under $D_{-s}$
for all $D_s$-cycles of shifts at most $j$, for $j<0$. The output
has shifts at most $j+1$. Start below the least possible shift.
Given the previous primitive operator $r$ for the opposite sign
through $j-1$, put
\[
            B=(1-rD_s)L_j,\qquad A=D_{-s}L_{j+1}.
\]
Then $B$ is a projection onto these cycles and $BA=A$.
After taking the fixed matrix entries for $Q$, the image of
$B(Q)$ again consists of such cycles, since $D_s B=0$ and
$L_j B=B$. They induce zero on homology by strict negativity
and concentration. Splitting the complex over the field therefore
gives primitives, and cutting them at $j+1$ still gives primitives.
The lifting device on the matrix units, followed by $L_{j+1}$
on the output, proves the induction step.

At $j=-1$ this gives $t$ with $D_s t D_s=L_{-1}D_s$, using
primitives for the opposite sign. For the trace pairing
$\Tr(xy)$ we have $D_s^\dagger=sD_s$ and $L_{-1}^\dagger$
retains shifts at least one. Since $D_s$ lowers shift by one,
taking adjoints gives
\[
                D_s(t+s t^\dagger)D_s=D_s .
\]
These are equivariant generalized inverses, also in characteristic
two. On each homogeneous component take the appropriate sign
and the shift-raising part of the inverse. The differential of the
endomorphism complex then splits onto its image in every degree,
giving the required decomposition. Normalizer equivariance of
the resulting comparison still comes from the action on homology,
independently of the auxiliary inverses.

\paragraph{Choosing a permuted basis from the given columns.}
Here is a constructive alternative to the Krull--Schmidt step.
Let $P$ permute a basis $(v_x)_{x\in X}$ of $V$ and let $T$ be
any equivariant endomorphism. There is a union $S$ of $P$-orbits
such that
\[
           (Tv_x)_{x\in S},\quad ((1-T)v_x)_{x\notin S}
\]
together form a basis. In fact the orbit sums are a basis of
$V^P$. On this space expand $\det(T+(1-T))=1$ by columns.
Some choice of one column for each orbit has nonzero determinant.
Make the same choice for every point in that orbit. The resulting
map on $V$ is equivariant and injective on $V^P$. A nonzero
kernel would contain a nonzero fixed vector, a contradiction.
If $T$ is idempotent the two families are therefore permuted
bases of its image and kernel. In particular this selects whole
orbits of projected matrix units in the endomorphism complex.

In \eqref{eq:endo}, $Y_P$ denotes homology \emph{after} localization.
It need not be the Brauer quotient of $M$. Dualizing the complex
dualizes these local modules. A one-dimensional sign twist can
also be made on the complex, since a $p$-subgroup acts trivially
on the sign line in characteristic $p$.

\begin{cor}\label{cor:maximal}
Assume the concentration hypothesis for all $p$-subgroups.
The subgroups with $Y_P\ne0$ form the downward closure, under
subconjugacy, of the vertices of the indecomposable summands of $M$.
\end{cor}
\begin{proof}
If $Y_P\ne0$, some primitive projector has nonzero image.
A trace from a vertex $Q$ could not give this unless $\Gamma/Q$
had a $P$-fixed point. Conversely a vertex $Q$ has $Y_Q\ne0$,
and restriction of a $Q$-permuted basis of $\End_k(M)$ shows that
every subgroup of $Q$ also has nonzero Brauer quotient there.
\end{proof}

\begin{cor}\label{cor:mixed}
Let two complexes for $\Gamma$ satisfy the hypothesis of
Proposition~\ref{prop:local} at $P$. Suppose at every $Q\le P$
where both homologies are nonzero their degrees agree.
Use the resulting isomorphisms \eqref{eq:endo} to label the
summands with vertex $P$. Two such summands, one on each side,
are isomorphic if and only if their projective labels in
$k\Nx$-modules are isomorphic.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:local} to the direct sum and use
Lemma~\ref{lem:corner}. The two projections are chain maps.
The argument requires a splitting of the endomorphism complex
over $P$ only. This is useful even when $P$ is normal in $\Gamma$.
\end{proof}

\section{Partition flags and their fixed flags}\label{sec:flags}
For a finite bounded lattice $D$ write $C(D)$ for the chains of
its order complex relative to the subcomplex of chains missing at
least one endpoint. A basis in degree $i$ consists of the flags
\[
                  0=x_0<x_1<\dots<x_i=1.
\]
Only deletions of interior vertices survive, with the usual
alternating signs. For distinct endpoints this is the reduced
complex of the proper part shifted up by two, up to signs.
For the one-element lattice use one copy of the ground ring in
degree zero. The convention is functorial under automorphisms.
We use integral coefficients before specifying a base ring.

We use the chain version of the Bj\"orner--Walker
complementation formula \cite{BW}.

\begin{lem}[Complement calculation]\label{lem:comp}
Let $0<z<1$ in $D$ and suppose its complements form an antichain.
Up to a quasi-isomorphism equivariant for the stabilizer of $z$,
\[
 C(D)\longrightarrow\bigoplus_{y\text{ complements }z}
             C([0,y])\otimes C([y,1]).
\]
The arrow discards flags avoiding all complements, and splits
each remaining flag at its unique complement.
\end{lem}
\begin{proof}
In the proper part first keep $x$ with $x\vee z<1$.
The order maps $x\le x\vee z\ge z$ contract this subposet.
Of the remaining noncomplements, add $x$ in decreasing order.
Then $x\wedge z>0$. Its lower link consists of the $u<x$ with
$u\vee z<1$ and contracts by $u\le u\vee(x\wedge z)\ge x\wedge z$.
Indeed the join on the right of $u$ cannot equal $x$.
Thus the full link is contractible, so adding $x$ does not change
reduced homology. We used only the ordinary order homotopy lemma
(comparable order maps induce homotopic maps).
The discarded subcomplex is therefore acyclic. In the quotient
the deletion of $y$ vanishes. The signs for the remaining deletions
are exactly those of the tensor differential. The quotient map
is equivariant regardless of the order chosen in the acyclicity
argument.
\end{proof}

\paragraph{An integral contraction.}
One can strengthen the quasi-isomorphism to an equivariant chain
homotopy equivalence, with a section and homotopy commuting with
change of coefficients. We give the construction used in the
formal proof. Call a flag discarded if it contains no complement.
The discarded flags span a subcomplex $J$.

In a discarded flag let $b$ be the first member with $b\vee z=1$.
Then $b\wedge z>0$. Let $a$ be the last member which does not
contain $b\wedge z$, and set
\[
                       t=a\vee(b\wedge z).
\]
We have $a<t<b$, since $t\vee z=a\vee z<1$. Every member after
$a$ contains $t$. Inserting or deleting $t$ changes neither $a$
nor $b$, and the flag is still discarded. This pairs each short
flag, missing $t$, with a long flag containing $t$.

In the boundary $d$ the minor from long flags to short flags has
determinant $\pm1$. Indeed, under a deletion $b$ can only increase,
and for $b$ unchanged $a$ can only decrease. If both are unchanged,
a long flag can become short only by deleting $t$. Order the
pairs first by $b$ and then by reverse $a$, extending the partial
orders. This makes the minor triangular with diagonal entries
$\pm1$. For an arbitrary chain $x$ let $hx$ be the unique chain
on long flags such that $dhx$ agrees with $x$ on all short flags.
The map has degree one and is independent of that ordering.

Now $r=1-dh-hd$ commutes with $d$ and has no short coordinates.
For $x\in J$, both $rx$ and $drx$ have only long coordinates.
The same invertible minor gives $rx=0$. Since $r$ induces the
identity on the quotient, it factors through a chain section
of $C(D)\to C(D)/J$. This gives the assertion, including
equivariance by uniqueness of $hx$. The antichain condition is
needed for the description of the quotient by pairs of intervals.
The contraction of $J$ itself works without that condition.

\subsection{The global module}
Let $\Pi_n$ be the partition lattice ordered by refinement,
$C_n=C(\Pi_n)$. For $n\ge3$ take the partition with blocks
$[n-1]$ and $\{n\}$. Its complements join $n$ to one of the
other letters, and the upper intervals are copies of $\Pi_{n-1}$.
Starting at $n=1,2$, Lemma~\ref{lem:comp} gives free homology
of rank $(n-1)!$ in degree $n-1$ alone.

We give a determinant formula for the signed identification.
It replaces the binary-tree sign calculation of the first version.
A maximal flag $\sigma$ has $n$ rows, one per partition, including
the endpoints. For a word $w$ using each letter once, write $e_w(j)$
for the predecessor of $j$, taking the first letter as its own
predecessor. Give a partition $\pi$ the row
\[
 R_w(\pi)_j=[\,e_w(j)\text{ and }j\text{ are in the same block of }\pi\,],
 \qquad 1\le j\le n.
\]
Let $\Delta_w(\sigma)$ be the determinant of these rows in flag
order. Send the dual maximal flag to $\sum_w\Delta_w(\sigma)w$.

To check the relations let $u<v$ be the neighbors of a missing
rank, with $r$ possible insertions. For any pair of letters
separate at $u$ and together at $v$ exactly one insertion joins
them, the merger of their two blocks. Hence
\[
                 \sum_{u<s<v}R_w(s)=(r-1)R_w(u)+R_w(v).
\]
Both rows on the right already occur in the determinant. The
incidence sign is independent of the insertion, so multilinearity
kills the coboundary. Relabeling permutes the columns and thus
contributes exactly the sign of the permutation.

Now use the flag whose $i$th partition collapses $[i]$ to one
block, and write $u_j=([i\ge j])_{1\le i\le n}$. For a word on
$[m]$, leave $u_j$ in every unused column $j>m$. The first
letter contributes $u_1$ and each subsequent letter $j$ contributes
$u_{\max(j,e_w(j))}$. Starting with $m=1$ gives determinant one.
Inserting $m$ into a word on $[m-1]$ has three effects.
Appending it leaves the matrix unchanged. Prepending it exchanges
the columns $u_1,u_m$. Inserting it in the interior gives two
equal columns $u_m$. This is the coefficient recursion for the
left-normed bracket. For example $4312$ gives columns
$(u_3,u_2,u_4,u_1)$ and coefficient $+1$.

Thus the integral image contains all left combs. Their rooted
minor is the identity and the domain is free of rank $(n-1)!$.
Projection onto the rooted word coordinates is therefore a
surjection between free abelian groups of equal rank, hence an
isomorphism. This proves that the image is precisely the Lie
lattice. In homological grading, with dual cells in negative degrees,
\begin{equation}\label{eq:global}
 D_n=C_n^\vee\otimes\sgn_n,\qquad
             H_{-(n-1)}(D_n)=L_n .
\end{equation}
The complex and its homology are free over $\Z$, so this
identification commutes with arbitrary change of scalars.

\subsection{The linear building}
Let $B_a=C(\{\text{linear subspaces of }\F_p^a\})$, and put
$\St_a=H_a(B_a)$. This gives $k$ in rank zero. In rank one the two
endpoints give a single flag in degree one. In greater rank take
a hyperplane for $z$. The complements are the $p^{a-1}$ lines off it,
with upper interval the subspace lattice in dimension $a-1$.
Hence the homology is free in degree $a$ alone of rank
$p^{\binom a2}$. With a fixed complete flag let $U_a$ denote
the upper unitriangular group. It acts transitively on the lines
off its distinguished hyperplane, with point stabilizer $U_{a-1}$.
By induction $\St_a|_{U_a}$ is regular. In particular $\St_a$,
and also its dual twisted by any linear character, is projective
in characteristic $p$ by restriction to a Sylow subgroup. Its
restriction there also proves absolute indecomposability, and
its endomorphism ring has residue field $k$ by the action on
the one-dimensional space of $U_a$-coinvariants.

\subsection{Fixed partitions}
A flag is fixed if and only if every member is fixed. A sign line
is trivial on a $p$-group over $k$, so $D_n(P)$ is calculated by
dualizing $C(\Pi_n^P)$ and twisting by the restricted sign.
Here and below $C_n(P)$ denotes the termwise Brauer quotient.

\begin{prop}\label{prop:fixed}
Let $1\ne P\le\Symn$ be a $p$-group. Unless $P$ is elementary
abelian and acts freely, $C_n(P)$ is acyclic. In the remaining case
put $P=E=\F_p^a$, $q=p^a$, $t=n/q$, and identify the letters with
$E\times[t]$. Then
\[
 N=N_{\Symn}(E)=E^t\rtimes(\GL(E)\times\sym_t),\qquad
 \Nx=N/E=W\rtimes(\GL(E)\times\sym_t),\quad W=E^t/\Delta E.
\]
The only homology group of $D_n(E)$, in degree $-(t-1+a)$, is
\begin{equation}\label{eq:local}
 Y_E=\Ind_{\GL(E)\times\sym_t}^{\Nx}
          \big((\St_a^\vee\otimes\epsilon^t)\boxtimes L_t\big),
 \qquad
 \epsilon=\sgn(\GL(E)\text{ on the set } E).
\end{equation}
\end{prop}
\begin{proof}
Take the orbit partition $z$. If $P$ is intransitive, $z$ is
interior. A complement meets each orbit at most once per block.
The sets of orbits met by two blocks are equal or disjoint,
since blocks meeting a common orbit are carried one to the other
by some element of $P$. The join condition thus forces each block
to meet every orbit. Equivalently a complement identifies all
orbits $P$-equivariantly. These complements form an antichain,
possibly empty. Their lower intervals in $\Pi_n^P$ are $\Pi_t$
by restriction to a single transversal block. Their upper intervals
are the invariant partitions of a transitive $P$-set $P/H$,
that is the subgroup interval $[H,P]$ for a point stabilizer $H$.
In the transitive case we have the latter interval directly.

If $H\Phi(P)>H$, joining with the Frattini subgroup $\Phi(P)$
contracts the proper part of this interval. Indeed every proper
subgroup lies in a maximal subgroup, which contains $\Phi(P)$.
Otherwise $H$ contains $\Phi(P)$ and is normal. The isomorphic
orbits together give a faithful action, so $H=1$ and $P$ is
elementary abelian. This proves the vanishing and identifies
the transitive interval in the remaining case with the linear
building lattice.

A normalizing permutation induces a common automorphism of $E$,
permutes the orbits and translates each separately. This gives
the displayed normalizer. The complements are a regular $W$-set.
At the complement with transversal blocks $\{e\}\times[t]$ the
stabilizer modulo $E$ is $\GL(E)\times\sym_t$. The linear group
acts on the upper interval and $\sym_t$ on the lower. Thus
Lemma~\ref{lem:comp} gives the asserted degree and the induced
module before duality. For $t=1$ there is a single building factor.
After dualizing, \eqref{eq:global} in degree $t$ contributes
$L_t\otimes\sgn_t$. The sign on the original letters contributes
$\epsilon^t\boxtimes\sgn_t^{\,q}$ on the complement stabilizer.
The product $\sgn_t^{\,q+1}$ is trivial over $k$, including for
$p=2$. This proves \eqref{eq:local}, with no assumption on $p\mid t$
or on a splitting of the diagonal inside $E^t$ as an $\sym_t$-module.
\end{proof}

For $P=1$ we have $Y_1=L_n$, consistent with $a=0$.
In particular, if $V\le E$ has codimension $c$, the homology
degree and dimension are
\begin{equation}\label{eq:dimension}
  -(tp^c-1+a-c),\qquad
  y_b=p^{\binom b2}(p^b)^{\,n/p^b-1}(n/p^b-1)!,
          \quad b=\dim V=a-c.
\end{equation}

\section{Affine homology in defining characteristic}\label{sec:affine}
For an elementary abelian group $E$ of rank $a$ put
\[
 F(E)=C(\{\text{affine subspaces of }E,\ \text{including }\varnothing\}),
 \qquad M(E)=H_{a+1}(F(E)),\qquad A_E=E\rtimes\GL(E).
\]
For $E=0$ this is the point with the empty flat adjoined, so
$M(0)=k$. For $a>0$ this is the affine group module on the reduced
homology in degree $a-1$ of the proper nonempty affine flats.
We keep the integral notation $M_{\Z}(E)$ when needed.

\begin{lem}\label{lem:affine}
The homology is free and concentrated in the indicated degree with
rank $s_a=\prod_{j=1}^a(p^j-1)$. For each $V\le E$ the fixed
flag complex is $F(E/V)$ with the residual translation action.
Over $k$ the restriction of $M(E)$ to $E$ is an absolutely
indecomposable endo-permutation module of vertex $E$.
\end{lem}
\begin{proof}
For $a>0$ take the origin as the distinguished lattice element.
Its complements are the hyperplanes not containing the origin,
uniquely written $\ell(x)=1$ for a nonzero linear form $\ell$.
There are $p^a-1$ of them. Their lower intervals are affine lattices
in dimension $a-1$, and the upper intervals have rank one.
Lemma~\ref{lem:comp} proves the rank and degree. The nonempty
$V$-stable flats are exactly the inverse images of nonempty
affine flats in $E/V$.

We show that in positive rank the translation module has no
projective summand. The top chains have a free basis action, with
orbits indexed by complete direction flags and basis positions in
each orbit indexed by the first point. Fix such a flag and delete the
point. For each resulting face the cycle equation says that the
coefficients sum to zero along the corresponding line. This includes
$a=1$, when that line is all of $E$. Summing over parallel lines
shows that the coefficients in each orbit have augmentation zero.
The norm of $E$ therefore kills the entire top homology,
which is a submodule of the top chains. It would act nontrivially
on any free summand.

Apply Proposition~\ref{prop:local} and Lemma~\ref{lem:corner} with
$\Gamma=E$. For $V<E$ the local module $M(E/V)$ has no
projective summand over $E/V$ by the same calculation. At $V=E$
it has dimension one. This leaves a single indecomposable summand,
once, with full vertex. The same proof works over all extensions
of $k$.
\end{proof}

Write $S_a$ for $M(E)$ as a translation module. Transport between
copies of $E$ is harmless because the action extends to $A_E$.

\begin{prop}\label{prop:regular}
Over $\Z$ and after any base change one has
\[
       (M(E)\otimes\St_a^\vee)|_{\GL(E)}\cong k\GL(E)
\]
with the ground ring on the right understood accordingly.
\end{prop}
\begin{proof}
The assertion starts in rank zero. Take the hyperplane $\ell=1$
as above, and write $E'=\ker\ell$. Its stabilizer in $\GL(E)$
is the affine group $A_{E'}$, acting on the hyperplane after
choosing an origin there. The complement calculation gives
$M(E)|_{\GL(E)}=\Ind_{A_{E'}}^{\GL(E)}M(E')$.
In the linear lattice take the distinguished hyperplane $E'$.
Its complementary lines form one $A_{E'}$-orbit with stabilizer
$\GL(E')$, and the quotient by a chosen line identifies with $E'$.
Hence $\St_a^\vee|_{A_{E'}}=\Ind_{\GL(E')}^{A_{E'}}\St_{a-1}^\vee$,
also in rank one by inspection. Now the tensor identity twice
reduces the left side to induction of
$(M(E')\otimes\St_{a-1}^\vee)|_{\GL(E')}$ from $\GL(E')$.
Use induction on $a$.
\end{proof}

\subsection{Matching the degrees}
If $B$ is a finite set with an action, use $R(B)$ for reduced chains
of the one-point compactification of the real permutation space
$\R[B]$. Concretely take a cube $[-1,1]^B$ relative to its boundary
and barycentrically subdivide the face structure. The fixed chains
for a subgroup $V$ give the cube on its orbits relative to the
boundary. Indeed a stable face specifies the same entry, $-1,1$ or
free, along each orbit. Thus the fixed homology is a line in
degree $|V\backslash B|$ with the orientation action on those
orbits. This model uses only permutation chains, even over $\Z$.

Let $E$ act freely on $n$ letters in $t$ orbits. As a complex for
$A_E$, in homological grading, put
\begin{equation}\label{eq:match}
          K_{E,t}=
          \big(F(E)\otimes(R(E)^\vee)^{\otimes t}\big)[-a],
\end{equation}
where the shift lowers degrees by $a$. The copies are separate
tensor factors, with no action of $\sym_t$ permuting them.
A subgroup $V\le E$ of codimension $c$ gives the degree
\[
          (c+1)-tp^c-a=-(tp^c-1+a-c),
\]
exactly \eqref{eq:dimension}. The global homology is $M(E)$
tensored with the $t$-th power of the sign of $A_E$ acting on $E$.
At $V=E$ the homology is the trivial line for $\GL(E)$, as
the quotient affine space is a point and the quotient set is a
singleton. This convention selects top homology as
the source of the left ideal \eqref{eq:dynkin}.

\section{The summands and their Green correspondents}\label{sec:green}
First we isolate a feature of the induction in \eqref{eq:local}.
Let $W$ be a finite $p$-group and $J=W\rtimes B$.
If $X$ is a $kB$-module, then
\[
                  (\Ind_B^J X)_W=X.
\]
Every nonzero $kJ$-module has nonzero $W$-coinvariants, by
nilpotence of the augmentation ideal of $kW$. Thus induction here
preserves indecomposability and reflects isomorphisms. It
preserves projectives, and coinvariants send projectives to
projectives, as is seen on regular modules. This proves all three
assertions for a given direct sum decomposition and hence for all
summands of this induced module. No splitting of the
coinvariants functor on arbitrary $J$-modules is involved.

Tensoring externally with
$B_a'=\St_a^\vee\otimes\epsilon^t$ also preserves
indecomposability, reflects isomorphisms and preserves and reflects
projectivity. Indeed $\End_{\GL(E)} B_a'$ is local with residue
field $k$. The endomorphism ring of $B_a'\boxtimes X$ is its
tensor product with $\End_{\sym_t} X$. Factoring out a nilpotent
ideal gives the latter ring. Restriction to $\sym_t$ and
Krull--Schmidt give reflection of isomorphism and projectivity.
It follows that the projective summands of $Y_E$ are precisely
\begin{equation}\label{eq:label}
       J_E(P)=\Ind_{\GL(E)\times\sym_t}^{\Nx}(B_a'\boxtimes P),
               \qquad P\mid L_t^{\prj},
\end{equation}
with the multiplicities of the indecomposable projectives $P$.
Here and in Theorem~\ref{th:green}, $P$ denotes a nonzero
indecomposable direct summand of $L_t^{\prj}$.

By Propositions~\ref{prop:fixed} and \ref{prop:local} the endomorphism algebra of
$L_n$ is $p$-permutation. Lemma~\ref{lem:corner} excludes every
nonfree or nonelementary vertex, and \eqref{eq:label} proves
\eqref{eq:bijection}. All free actions of $E$ with $t$ orbits
are conjugate as subgroups of $\Symn$.

\begin{thm}\label{th:green}
Let $E$ be as in \eqref{eq:label} and let $P$ be a nonzero
indecomposable direct summand of $L_t^{\prj}$. Write $H=A_E\times\sym_t$
inside $N$, acting by the same affine transformation on every copy
of $E$ and by permutations of the copies. Inflate $\St_a^\vee$
from $\GL(E)$ to $A_E$. Then the Green correspondent in $N$ of
the summand with label $P$ is
\begin{equation}\label{eq:green}
        G_E(P)=\Ind_H^N\big((M(E)\otimes\St_a^\vee)\boxtimes P\big).
\end{equation}
This entire induction is indecomposable, of dimension
$q^{t-1}|\GL(E)|\dim P$. Its restriction to $E$ is a sum of
copies of $S_a$. The original summand is the unique summand
with vertex $E$ up to conjugacy in
$\Ind_H^{\Symn}((M(E)\otimes\St_a^\vee)\boxtimes P)$,
and occurs there once.
\end{thm}
\begin{proof}
For $a=0$ this is tautological. Assume $a>0$.
Restrict $D_n$ to $N$. For comparison construct the complex
\begin{equation}\label{eq:aux}
 \Ind_H^N\big((K_{E,t}\otimes\St_a^\vee\otimes\epsilon^t)
                                      \boxtimes P\big).
\end{equation}
The character $\epsilon$ is inflated from $\GL(E)$.
All terms are $p$-permutation. In particular $P$ is projective,
and the Steinberg factor inflated to $A_E$ is $p$-permutation.
On global homology the orientation from \eqref{eq:match} cancels
$\epsilon^t$, since the sign of translations is trivial over $k$.
This gives \eqref{eq:green}.

Every $V\le E$ fixes every coset of $H$ in $N$, since $E$ is
normal and contained in $H$. Each coset term therefore gives
the same degree, computed at a conjugate of $V$ in $E$.
This agrees with the local degree for $D_n$ by \eqref{eq:match}.
At $E$ itself the local homology of \eqref{eq:aux} is
exactly $J_E(P)$ as an $\Nx$-module. It is one indecomposable
projective. Thus by Lemma~\ref{lem:corner} the global homology
of \eqref{eq:aux} has just one indecomposable summand of
vertex $E$, once.

There are no further summands. The module in \eqref{eq:green}
is relatively $E$-projective. Before induction the tensor factor
for $H/E$ is projective, and tensoring its inflation with an
$H$-module gives a relatively $E$-projective module by the
tensor identity. Restriction to $E$ consists entirely of copies
of $S_a$, by normality, Lemma~\ref{lem:affine}, and invariance
under automorphisms. A summand relatively projective for a
proper subgroup of $E$ would restrict to a sum of modules
relatively projective for proper subgroups of $E$, by Mackey.
This contradicts Krull--Schmidt. The dimension follows from
Proposition~\ref{prop:regular} and $[N:H]=q^{t-1}$.

Now take a projector of $L_n$ at vertex $E$ with local image
cutting out $J_E(P)$. Regard it as an $N$-projector. The
Brauer map on this element of $\End_k(L_n)^E$ has not changed.
Of the primitive $N$-projectors into which it splits, just one
has nonzero local image, and that image cuts out the same
projective. Hence its summand has vertex $E$ by
Lemma~\ref{lem:corner} applied in $N$. Corollary~\ref{cor:mixed}
identifies it with \eqref{eq:green}. This is the Green
correspondent \cite{Gr}.

For completeness, write $X$ for the original summand. Choose
$u\in\End_k(X)^E$ with $\Tr_E^{\Symn}u=1_X$ and decompose
$1_X$ into primitive $N$-projectors $e_i$. If $b(e_i)=0$ then
$\Tr_E^{\Symn}(e_i u)$ is a sum of proper-subgroup traces, so
cannot be a unit in the local ring of $X$. Since the sum over $i$
is the identity, the unique term with $b(e_i)\ne0$ is a unit.
It equals $\Tr_N^{\Symn}(e_i\Tr_E^N u)$, which factors through
$\Ind_N^{\Symn} G_E(P)$. Hence $X$ occurs there.
On restricting this induction to $N$, the identity double coset
gives $G_E(P)$, and every other coset term is relatively projective
for subgroups of $N\cap{}^g E$, $g\notin N$, by Mackey.
None can contain $E$ up to $N$-conjugacy since $gEg^{-1}\ne E$.
Their identity maps therefore have zero Brauer image at $E$.
Any summand with vertex $E$ upstairs has a nonzero such image,
by the trace argument of Lemma~\ref{lem:corner}, and hence
requires the single copy of $G_E(P)$ on restriction.
This proves uniqueness and also gives the asserted source,
finishing the proof of Theorem~\ref{th:main}.
\end{proof}

There is no field-of-definition ambiguity in the assertion.
The simple modules of symmetric groups are split over the prime
field \cite{J}, so the labels and their projective covers are
absolutely indecomposable. In the proof of Lemma~\ref{lem:corner}
the endomorphism ring of a summand maps onto the endomorphism
ring of its projective label with kernel in the radical.
The residue field of the latter is $k$, by the coinvariants
and tensor arguments above (coinvariants split the induced
endomorphisms coming from the complement, and an endomorphism
zero on coinvariants has image in the augmentation radical).
Thus the global summands also remain indecomposable after any
extension of the field.

\subsection{How the two induction arguments compare}\label{subsec:alternative-green}
There are two changes in the formal proof that matter for
identifying the modules. We describe them explicitly.

\paragraph{Reduction on fixed vectors.}
One can recover the smaller projectives without first splitting off
the building factor. Suppress the common sign twist, take
$G=\Nx$, $H_0=\sym_t$, and let $S$ be a Sylow $p$-subgroup of
$\GL(E)$. Put $U=W\rtimes S$. Then $U\rtimes H_0$ has index
prime to $p$ in $G$. Write $Z$ for the partition cohomology on
the orbits and $Y$ for the unsigned local cohomology on the letters.
It is a sum of fibres $Z\otimes\St_a^\vee$ indexed by $W$.
We have $\dim Y=|U|\dim Z$.

Here is a way to see the needed regularity directly from support.
For $1\ne V\le U$ its preimage $Q$ in $N$ preserves every
$E$-orbit and has order greater than $|E|$. Thus it cannot act
freely, and $(\End_k L_n)(Q)=0$. Write a $Q$-fixed endomorphism
as a sum of proper traces. On passing to the quotient at $E$,
terms from subgroups not containing $E$ disappear, by grouping
cosets in $E$-orbits. The others become proper traces at $V$.
Starting with the identity and repeating this descent gives
$1=\Tr_1^U(f)$ on $Y$. For $0\ne y\in Y^U$ the ordinary norm
$N_U$ therefore satisfies $N_U(fy)=y$.

A pure tensor in the zero fibre can consequently be chosen with
nonzero norm, since $U$ is transitive on the fibres. Fix its
second factor $b$ and set $i(v)=v\otimes b$ in that fibre.
Endomorphisms of $Z$ applied on every fibre commute with $U$,
so $N_Ui$ is injective. It follows that
$kU\otimes Z\to Y$, $u\otimes v\mapsto u i(v)$, is an
isomorphism. Its kernel has no fixed vector and the dimensions agree.

Restriction to $Y^U$, identified with $Z$ by $N_Ui$, now gives
a surjection $\End_G Y\to\End_{H_0}Z$. A lift acts on the first
factor in every fibre. The kernel lowers the filtration by
successive $U$-socles, hence is nilpotent. For the trace ideals
let $a_0:Y\to Z$ read the coordinate of $1\in U$. The map
$f\mapsto a_0 f N_Ui$ commutes with $H_0$-conjugation and sends
$G$-traces into $H_0$-traces. Conversely if
$v=\Tr_1^{H_0}(w)$, the $U$-trace of $i v a_0$ is precisely the
lift of $v$ just described, by evaluation on every $u i(x)$.
Thus the $G$-trace of $i w a_0$ is that lift multiplied by the
invertible index $[G:U\rtimes H_0]$. As in Lemma~\ref{lem:corner},
lifting corner maps now preserves and reflects isomorphism and
projectivity of the primitive summands. Finally
$Z\simeq L_t\otimes\sgn_t$, so untwisting recovers the same
smaller labels. For this conclusion it suffices to know that no
nonzero idempotent dies in the kernel.

\paragraph{One Boolean complex and the two signs.}
For a finite set $X$ let $B(X)$ be the endpoint complex of its
Boolean lattice. Its homology is the sign line in degree $|X|$.
Indeed the proper part subdivides the boundary of a simplex,
and the endpoint convention also gives the result in sizes zero
and one. A subgroup fixes exactly the flags of subsets of its
orbit set. For the comparison with $C_n^\vee$ one may therefore
use, on the $H$-side of Theorem~\ref{th:green}, the single complex
\[
                 (B(E\times[t])^\vee\otimes F(E))[-a]
\]
tensored with $\St_a^\vee\boxtimes P$. At $V\le E$ of codimension
$c$ this has degree $-tp^c+c+1-a$. Globally its extra character
is the sign on the $n$ letters, just as for $C_n^\vee$.
At $E$ the extra character is the sign on the $t$ orbits, just
as for $Z$. Twisting both global modules by the letter sign
removes the first character. Locally the two permutation signs
combine to $\sgn_t^{q+1}=1$ and the linear factor is
$\epsilon^t$. Thus the second construction gives \eqref{eq:label}
and \eqref{eq:green} with exactly the stated duals. It neither
identifies the two chain models term by term nor requires a
splitting of the diagonal translation submodule.

\section{Counting the labels}\label{sec:labels}
\begin{lem}\label{lem:rank}
Let $A=k\Gamma$ be split, $w\in A$, $D$ simple, and $P(D)$ its
projective cover. The multiplicity of $P(D)$ in $Aw$ is the rank
of $w$ on $D$.
\end{lem}
\begin{proof}
Restriction $\Hom_A(A,D)\to\Hom_A(Aw,D)$ has image of dimension
$r=\rank(w|D)$, by evaluation at $w$. The head maps on any
copies of $P(D)$ in $Aw$ extend across $A$, since the projections
onto those copies extend by injectivity of projectives.
Thus there are at most $r$ copies. Conversely choose $r$ maps
from $A$ whose restrictions are independent. Together they give
a surjection $Aw\to D^r$, since $\End_A D=k$. Lift the combined
map on $A$ to $P(D)^r$ by projectivity of $A$. Its restriction
to $Aw$ is onto modulo the radical and hence onto. It splits.
\end{proof}

\paragraph{An alternative proof, one summand at a time.}
Only $\End_A D=k$ is needed for the chosen simple.
Let $\pi:P(D)\to D$ be its cover. Restrict a map $A\to D$
first to $Aw$, then to an indecomposable summand $X$ of $Aw$.
The map on $A$ lifts through $\pi$. If its restriction to $X$
is nonzero, the lift on $X$ is onto $P(D)$ by minimality of the
cover. It splits, so $X\simeq P(D)$. On each such copy all
restrictions are scalar multiples of the head map. Conversely
each of these coordinate maps extends to $A$, by injectivity
of $P(D)$ applied to the projection before composing with $\pi$.
They give a basis of the restriction image. Evaluation at $w$
identifies that image with $wD$. This proof also handles rank
zero and is the one used in the formal count.

We give small integral tests that work in every degree. In the
notation of Lemma~\ref{lem:eight}, let
$v_b=x_{12}-x_{1b}-x_{32}+x_{3b}$.
\begin{lem}\label{lem:entries}
For $m\ge5$ the integral entry $\langle w,\omega_m v_4\rangle$
is $m-2$. For $m\ge8$ the entry $\langle w,\omega_m v_8\rangle$
is $1$. Whenever the entry is nonzero in $k$, $L_m$ has a nonzero
projective summand.
\end{lem}
\begin{proof}
Extend permutations by the identity and use \eqref{eq:entry}.
We have $F_r(i,j)=0$ for $j>\max(5,r+1)$.
For $r\ge4$ the entries $F_r(1,j)$ stay constant at their
values for $r=4$, since the new second term contains the letter
$r+2$. At $r=4$ the entries for $(1,2),(1,4),(2,3),(3,4)$
are respectively $0,-3,-1,-1$. Hence
\[
               F_r(2,3)=-1,\qquad F_r(3,4)=r-5
                      \qquad(r\ge4).
\]
Also $F_r(2,j)=0$ for $j\ge7$ by induction, whence $F_r(3,8)=0$
for $r\ge4$. Taking $r=m-1$ gives the entries.

Put $g_b=(2\,5)(3\,b)(4\,b)$, interpreting a repeated-letter
swap as the identity. Then $g_b w=v_b$, so
$g_b\kappa\omega_m$ is nonnilpotent when the entry is nonzero.
One can work over the prime field as in Lemma~\ref{lem:eight}.
Equivalently, in a finite-dimensional algebra a nonnilpotent element
$u$ gives a nonzero idempotent in $Au$ by Fitting decomposition
for right multiplication by $u$ on $A$. Its stable image lies
in $Au$, and projection onto that image is right multiplication
by the required idempotent.
\end{proof}

\begin{prop}\label{prop:pr}
If $p\mid m$, then $L_m^{\prj}\ne0$ if and only if $m\ge5$.
If $p\nmid m$, then $L_m$ is projective, and is indecomposable
if and only if $m\le3$.
\end{prop}
\begin{proof}
Suppose $p\mid m$. For $m=2,3,4$ the dimension $(m-1)!$ is
smaller than a Sylow order. For odd $p$ and $m\ge5$ use $m-2$
in Lemma~\ref{lem:entries}. For $p=2$ and $m\ge8$ use the unit
entry. At $(p,m)=(2,6)$ the point permutation module gives
\[
     \langle e_1-e_4,\omega_6(e_1-e_3)\rangle=-9.
\]
Indeed the coefficients at $e_1,\ldots,e_6$ of
$\omega_6 e_i$ are supported on $e_1,e_2$ and the coefficient
of $e_1$ is $(-1)^{i-1}\binom5{i-1}$ by the cycle recurrence.
The operator $(3\,4)(1-(1\,4))\omega_6$ has nonzero eigenvalue
on $e_1-e_3$, so the preceding argument applies.

Now let $p\nmid m$. The identity $\omega_m^2=m\omega_m$
\cite[\S1.1]{BDEM} gives projectivity. The cases $m=1,2$ are
one-dimensional. For $m\ge3$ the augmentation summand $U$ in
the point permutation module is simple. Taking a difference
under a transposition produces a nonzero multiple of an elementary
difference, since $U$ contains no nonzero constant. Also
$\omega_m e_1=e_1-e_2$, and $\omega_m$ kills constants.
This already proves simplicity of $L_3$ for $p\nmid3$ by dimension.

Assume $m\ge4$. For odd $p$ the sign twist of $U$ is a second
simple, distinguished by the dimensions $m-2$ and $1$ of the
$+1$ eigenspaces of a transposition. The sign-twisted operator
$\prod_{j=2}^m(1-(-1)^{j-1}\zeta_j)$ kills constants and takes
$e_1$ to $e_1+e_2-2e_3$. This follows at $m=3$ by multiplication,
and subsequent steps do not change the value because the
preceding product kills the new letter. Use Lemma~\ref{lem:rank}.
For $p=2$ we have $m$ odd and $m\ge5$. If $U$ were the only
simple on which $\omega_m$ acts nontrivially, $g_4\kappa\omega_m$
would kill all simples, since $\kappa$ kills the point permutation module.
This would put it in the nilpotent radical, contrary to
Lemma~\ref{lem:entries}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classification}]
The order $p^d$ row supplies the summands of $L_m$. For $d=1$
this is the only positive-rank row. For $d>1$ the first row,
of order $p$, is also present as soon as $n/p\ge5$.
If $n/p<5$, every smaller degree divisible by $p$ likewise
contributes no projectives. Enumerating $p\mid(n/p)$ with $n/p\le4$
gives just the stated exceptions.
\end{proof}

\section{Source classes and local multiplicities}\label{sec:source}
For $V\le E$ of codimension $c$, Proposition~\ref{prop:local} gives
\begin{equation}\label{eq:sourcebr}
       (\End_k S_a)(V)\cong\End_k M(E/V)
                    \qquad\text{as $E/V$-algebras}.
\end{equation}
In particular the marks of the permutation module $\End_k S_a$
are the squares $s_c^2$. Applying Lemma~\ref{lem:corner} now in
the group $V$ itself, we see that $\Res_V^E S_a$ has exactly $s_c$
summands of vertex $V$, all of one type. This type is $S_{\dim V}$.
Indeed compare $F(E)|_V$ with $F(V)$ shifted up by $c$.
The degrees agree for every subgroup of $V$.
Corollary~\ref{cor:mixed} applies, as both labels over the trivial
group are $k$. Comparing $D_n|_V$ with $K_{V,n/|V|}$
likewise shows that for a free elementary abelian $V\le\Symn$
of rank $b$,
\begin{equation}\label{eq:caps}
 \Res_V L_n\text{ has exactly }y_b\text{ summands of full vertex,
 all isomorphic to }S_b .
\end{equation}
For $b=0$ this just states the dimension.

\subsection{The class in the Dade group}
Write $[\ ]$ for the class of a capped endo-permutation module.
Here a cap is an indecomposable summand with vertex the full
$p$-group. The group operation is tensor product, inversion is
duality, and two modules with isomorphic caps have the same class.
For $Q<E$ write $\Omega_{E/Q}$ for the kernel of the augmentation
$k[E/Q]\to k$, inflated to $E$.

\begin{thm}\label{th:source}
For $j\ge1$ let $\beta_j=\prod_{i=1}^{j-1}(1-p^i)$. Then
\[
      [S_a]=\sum_{Q<E}\beta_{\operatorname{codim} Q}
                                       [\Omega_{E/Q}].
\]
More strongly, in the tensor product specified by this formula,
using duals for negative coefficients, the summand of full
vertex is $S_a$ with multiplicity one.
\end{thm}
\begin{proof}
For $V\le E$ put $c=\operatorname{codim} V$. Then
\begin{equation}\label{eq:mobius}
                 c=\sum_{V\le Q<E}\beta_{\operatorname{codim} Q}.
\end{equation}
To see this, let $\genfrac{[}{]}{0pt}{}{c}{i}_p$ count the $i$-spaces in a
$c$-space. The identity
\[
   B_c(z)=\prod_{i=0}^{c-1}(1-p^i z)
         =\sum_{i=0}^c \genfrac{[}{]}{0pt}{}{c}{i}_p(-1)^i p^{\binom i2} z^i
\]
follows by induction using a hyperplane. At $z=1$ this gives
the subspace M\"obius coefficients, since the sum is zero in
every positive dimension. Thus the M\"obius transform of
codimension at codimension $j>0$ is
$jB_j(1)-B_j'(1)=\beta_j$.

Take $k[E/Q]\to k$ in degrees $1,0$. Its local homology at $V$
is in degree $1$ if $V\le Q$ and degree $0$ otherwise.
Use the indicated tensor powers of these complexes, dualizing
for negative coefficients. Shift up by one. By \eqref{eq:mobius}
the local degrees are $c+1$, those of $F(E)$. At $E$ itself
there is exactly one local dimension. Apply the mixed comparison
and Lemma~\ref{lem:affine}. This also gives the class, in agreement
with the dimension function method of Yal\c c\i n
\cite[Proposition 5.7]{Y}.
\end{proof}

For $p=2$ a hyperplane contributes a trivial line. At $a=3$
the class thus has exponent $3$ at the trivial subgroup and
$-1$ at each line, and the cap has dimension $21$.
At $(p,a)=(3,2)$ the exponents are $-2$ at the trivial subgroup
and $1$ at each line, and the dimension is $16$. These are the
two source calculations in \cite[\S\S4.6--4.7]{BDEM}.

\section{Restriction to an arbitrary \texorpdfstring{$p$}{p}-group}\label{sec:marks}
Let $T\le\Symn$ be any $p$-group. Use $\mathcal E(T)$ for the
free elementary abelian subgroups of $T$, including $1$. For
$V\in\mathcal E(T)$ of rank $b$ put
\[
 r_T(V)=\#\{Q\in\mathcal E(T):V<Q,\ [Q:V]=p\},\qquad
 d_T(V)=[N_T(V):V].
\]
The count $r_T(V)$ includes each subgroup separately.
Recall $y_b$ from \eqref{eq:dimension}, setting $y_b=0$ when
$p^b\nmid n$.

\begin{thm}\label{th:marks}
There is a decomposition into indecomposables
\begin{align}
 \Res_T L_n&\cong
      \bigoplus_{[V]\in\mathcal E(T)/T}
      \big(\Ind_V^T S_{\dim V}\big)^{\oplus m_T(V)},\label{eq:restriction}\\
 m_T(V)&=\frac{y_b-(p-1)r_T(V)y_{b+1}}{d_T(V)} .
                                      \label{eq:onestep}
\end{align}
The indexing in the sum is by $T$-conjugacy. The formula holds
over $\ZZ$ as well, using the affine homology lattices, as proved
in Section~\ref{sec:integral}.
\end{thm}
\begin{proof}
First we give the argument over $k$.
For $Q\in\mathcal E(T)$ of rank $a$ and $t=n/|Q|$ take
$\Ind_Q^T K_{Q,t}$. Its homology over $k$ is $\Ind_Q^T S_a$.
At $V\le T$ only $V$-fixed cosets contribute to its termwise
Brauer quotient. This follows by using the induced basis.
At a fixed coset $xQ$ the local calculation is the one at
$x^{-1}Vx\le Q$. The degree thus agrees with that of $D_n(V)$
whenever a coset contributes.

At $Q$ the local homology is the regular module for $N_T(Q)/Q$.
For $|V|<|Q|$, each orbit of fixed cosets under $N_T(V)/V$ gives
a module induced from the stabilizer $xQx^{-1}/V$. Here we used
that $Q$ is abelian. The inducing module is the translation
module for the positive-dimensional quotient affine space,
since the orientation signs are trivial on $p$-groups over $k$.
Its norm is zero by Lemma~\ref{lem:affine}, hence the norm on
the induced module is zero by summing over cosets. Thus there
is no projective piece there. This proves directly by
Lemma~\ref{lem:corner} that $\Ind_Q^T S_a$ is indecomposable
of vertex $Q$. Now each nonzero projective label at $Q$ for
$D_n|_T$ is also a regular module, since $N_T(Q)/Q$ is a
$p$-group. Use Corollary~\ref{cor:mixed} and
Proposition~\ref{prop:fixed} to obtain \eqref{eq:restriction}.

For the multiplicities, restrict further to $V\in\mathcal E(T)$.
An orbit on $T/Q$ contributes a summand of full vertex in $V$
only if it is a fixed coset. Such a coset contributes $s_{a-b}$
copies, by \eqref{eq:sourcebr} and the discussion following it.
Consequently
\begin{equation}\label{eq:tri}
 y_b=\sum_{[Q]\in\mathcal E(T)/T,\ \dim Q\ge b}
       |(T/Q)^V|\,m_T(Q)\,s_{\dim Q-b}.
\end{equation}
Write $w(Q)=d_T(Q)m_T(Q)$. Each conjugate of $Q$ containing
$V$ is counted by $d_T(Q)$ cosets. Thus the right hand side is
\[
                     \sum_{Q\in\mathcal E(T),\,Q\ge V} w(Q)s_{\dim Q-b}.
\]
Subtract $p-1$ times the sum of the corresponding equations for
the $r_T(V)$ immediate overgroups. For a strict overgroup
$Q$ with $j=\dim Q-b$ the number of intermediate one-step choices
is $(p^j-1)/(p-1)$, the number of lines in $Q/V$. Its coefficient
becomes $s_j-(p^j-1)s_{j-1}=0$. Only $w(V)$ survives.
\end{proof}

Setting $V=1$ gives \eqref{eq:sylow-intro}, since each free
subgroup of order $p$ supplies $p-1$ such permutations.
The cancellation also has a dimension form.
\begin{cor}\label{cor:tail}
Let $A_b(T)$ count homomorphisms $\F_p^b\to T$ giving free
actions on the letters. If $p^b\mid n$ put $t=n/p^b$. The total
dimension in $\Res_T L_n$ of all summands of vertex rank at least
$b$ is
\begin{equation}\label{eq:tail}
                        A_b(T)(p^b)^{t-1}(t-1)! .
\end{equation}
It is zero if $p^b\nmid n$. In particular, weighting summands by
dimension, the probability of vertex rank at least $b$ is
\[
   \Pr_{g\in\Symn}\{gE_b g^{-1}\le T\}.
\]
Here $E_b$ is any fixed free elementary abelian subgroup of rank
$b$ when it exists.
\end{cor}
\begin{proof}
Let $F_b$ count subgroups in $\mathcal E(T)$ of rank $b$.
Multiply \eqref{eq:onestep} by $[T:V]s_b$ and sum over classes.
Converting each class to its members gives
\[
 s_b F_b y_b-s_b(p^{b+1}-1)F_{b+1}y_{b+1},
\]
since a rank $b+1$ group has $(p^{b+1}-1)/(p-1)$ hyperplanes.
This telescopes. Now $A_b(T)=|\GL_b(\F_p)| F_b$. For the
probability statement all free actions of the specified group
are conjugate and
$A_b(\Symn)=n!/((p^b)^t t!)$, by the centralizer order.
Dividing \eqref{eq:tail} by $(n-1)!$ gives the ratio of the two
counts.
\end{proof}

\begin{cor}[The full vertex law]\label{cor:law}
Fix a nested chain $1=E_0<\dots<E_d$ of free elementary abelian
groups with $\dim E_i=i$ and $d=v_p(n)$. Conjugate the whole chain
by a uniform permutation, and stop at the last subgroup contained
in $T$. Its $T$-conjugacy class has the same law as the vertex
of a summand of $\Res_T L_n$ chosen with probability proportional
to dimension, counting all copies.
\end{cor}
\begin{proof}
The rank $b$ member is uniform on all free subgroups of that
rank. Given the rank $b+1$ member, its predecessor is uniform
on its hyperplanes, by the normalizer action. For a specified
$V\in\mathcal E(T)$ multiply the probability of stopping at $V$
by $(n-1)!$. By the counts in Corollary~\ref{cor:tail} we get
\[
  s_b y_b-\frac{p-1}{p^{b+1}-1}r_T(V)s_{b+1}y_{b+1}
            =s_b d_T(V)m_T(V).
\]
Sum over the $[T:N_T(V)]$ conjugates to obtain precisely the
dimension belonging to that type. At the final rank the subtracted
term is zero.
\end{proof}

The affine modules themselves have the parallel restriction rule.
For $U<E$ of rank $u<a$,
\begin{equation}\label{eq:srestriction}
 \Res_U^E S_a\cong
 \bigoplus_{V\le U}
      \big(\Ind_V^U S_{\dim V}\big)^{\oplus(p^{a-u}-1)s_{a-\dim V-1}}.
\end{equation}
Indeed compare $F(E)|_U$ with $\Ind_V^U F(V)[a-\dim V]$
as in the proof of Theorem~\ref{th:marks}. The full-vertex
multiplicities at rank $b$ are now $s_{a-b}$. In the one-step
subtraction use $(p^{u-b}-1)/(p-1)$ immediate overgroups and
divide by $p^{u-b}$. This gives \eqref{eq:srestriction}.

For a Sylow subgroup $T_i$ on $p^i$ letters put $a_{i,b}=A_b(T_i)$.
Then $a_{i,0}=1$, $a_{0,b}=0$ for $b>0$, and for $i,b>0$
\begin{equation}\label{eq:wreath}
      a_{i,b}=a_{i-1,b}^p+
         (p^b-1)|T_{i-1}|^{p-1}a_{i-1,b-1},
       \qquad |T_j|=p^{(p^j-1)/(p-1)} .
\end{equation}
Indeed for the trivial action on the $p$ top blocks we choose
independently. Otherwise there are $p^b-1$ nonzero maps onto
the block cycle group. Fix one and a lift in $\F_p^b$ of its
distinguished generator. The image of the lift must have
product one around the cycle, leaving $p-1$ wreath coordinates
free. The kernel acts freely on the first block and commutation
then determines its action on the others. Elements outside the
kernel move all blocks. For $n=\sum_i n_i p^i$ multiply
$a_{i,b}^{n_i}$ over nonzero digits.
\paragraph{Examples.}
In degree eight at $p=2$ the Sylow restriction has one term each
of ranks $3,2$ and six terms of rank $1$. Their dimensions add
to $336+96+384=816$. In degree nine at $p=3$ the corresponding
positive-rank dimensions are $144+6\cdot54=468$.
Thus the latter restriction has a smaller projective-free part
than the original $1683$-dimensional projective-free part
\cite[\S4.7]{BDEM}.

In degree sixteen with $p=2$, \eqref{eq:wreath} gives $a_{4,1}=417$.
Here is the Sylow calculation. The second column counts all
free elementary abelian subgroups of the given rank. Copies
in the third column are summed over conjugacy classes.
\[
\begin{array}{c|r|r|r}
 b&\#\text{ subgroups}&\sum m_T(V)&\dim\Ind_V^T S_b\\ \hline
 4&32&1&2048\cdot315\\
 3&1248&12&4096\cdot21\\
 2&3032&216&8192\cdot3\\
 1&417&15993&16384\\
 0&1&39898845&32768
\end{array}
\]
The positive ranks give dimension $269015040=417\cdot 2^7\cdot7!$.
Over the Sylow subgroup of order $32768$ this counts
$15993+216+12+1=16222$ nonprojective copies.
The sixteen copies in Section~\ref{sec:intro} are over $\sym_{16}$.

\section{Taking translation invariants}\label{sec:sections}
We need the action after taking invariants, including the integral
lattice structure. We use relative buildings in the convention
of Sprehn and Wahl \cite[\S3]{SW}. For $0<D<B$ let
\[
 \mathcal T(B,D)=\{0<X<B:X+D=B\},\qquad
 \St(B,D)=\widetilde H_{\dim D-1}(\mathcal T(B,D);\Z).
\]
The homology is free in this single degree. Put
$\widehat E=\F_p\oplus E$, with $E$ the hyperplane at infinity.
The identification of an affine flat with the linear span of
its copy in $\{1\}\times E$ identifies $M_{\Z}(E)$ with
$\St(\widehat E,E)$. Thus for $0<U<E$ the relative building
join of Quillen, in the form of \cite[Theorem 3.6 and
Corollary 3.7]{SW}, gives
\begin{equation}\label{eq:join}
 M_{\Z}(E)\cong M_{\Z}(E/U)\otimes\St(\widehat E,U).
\end{equation}
The isomorphism respects the whole affine stabilizer of the
direction $U$. The general join is natural for triples $U<D<B$.
It splits $\St(B,D)$ into
$\St(B/U,D/U)\otimes\St(B,U)$. In the line case $\mathcal T(B,U)$
is the discrete set of complements of $U$. Iterating along
a flag gives
\[
       \rank\St(B,D)=
       \prod_{j=\dim B-\dim D}^{\dim B-1}(p^j-1).
\]

\begin{thm}\label{th:invariants}
For $0<U<E$ the norm image equals the invariant lattice.
As modules for the affine stabilizer we have
\begin{equation}\label{eq:inv}
      N_U M_{\Z}(E)= M_{\Z}(E)^U
         \cong M_{\Z}(E/U)\otimes\St(E,U),\qquad
      N_U=\sum_{u\in U}u .
\end{equation}
Only the first factor sees translations. Over any field the
norm image is obtained by base change. If $U=E\ne0$ the norm
and the integral invariants are zero.
\end{thm}
\begin{proof}
It suffices in \eqref{eq:join} to take $U$-invariants on the
second factor. Write $a=\dim E$, $d=\dim U$ and $r=a-d$.
Intersect a flag of $\mathcal T(\widehat E,U)$ with $E$.
This gives a flag in $\mathcal T(E,U)$. The lifts of
$B_0<\cdots<B_j$ are parametrized by $x\bmod B_0$ via
the affine flats $x+B_i$. The action of $U$ is transitive
on the lifts, and free for a full flag, since then $\dim B_0=r$.

An invariant top chain has one coefficient per full flag
downstairs. For every face except deletion of the least flat,
the cycle equations are unchanged. For that deletion they
are multiplied by $p$, since each possible least direction gives
$p$ cosets in the next flat, also when the next flat is $E$.
Thus the invariant cycles over $\Z$ are exactly the cycles
downstairs. A cycle downstairs lifts by taking all $x=0$.
Its norm gives precisely the invariant chain in question.
The norm image is saturated since integral invariants are
saturated. The same lift and norm, or reduction of this split
abelian group inclusion, proves the image assertion over a field.
For $U=E$ use the line sums in Lemma~\ref{lem:affine}.
\end{proof}

In characteristic $p$ the missing equation has a geometric
interpretation. Let $\mathcal T'(E,U)$ delete the least rank
from $\mathcal T(E,U)$. On the second factor of \eqref{eq:join}
the quotient of invariants by norms is
$\widetilde H_{d-2}(\mathcal T'(E,U);k)$.
Indeed, imposing all the other equations gives top relative
cycles modulo this subcomplex. The assertion follows from the
exact sequence of the pair and concentration in degree $d-1$
for the full building. Use augmented chains, including $d=1$.
For $U=E$ the mod $p$ invariants are $\St_a$. For every
direction flag the coefficients are constant in the point,
so that only the linear building equations remain.

\paragraph{The sequence for a line.}
Fix a line $U\le E$, $W=E/U$, $A=M_{\Z}(W)$.
In \eqref{eq:join} the second factor is the augmentation
kernel on the affine sections of $E\to W$.
These sections form one translation orbit $E/H$ for each
linear complement $H$ to $U$. There are $b=|W|$ such complements.
Consequently we have an exact sequence of translation lattices
\begin{equation}\label{eq:recursion}
 0\longrightarrow M_{\Z}(E)\longrightarrow
 \bigoplus_{H\oplus U=E}\Z[E/H]\otimes A
 \xrightarrow{\ \sum\mathrm{aug}\otimes 1\ }
 A\longrightarrow 0 ,
\end{equation}
where $A$ is inflated from $W$. For $a=1$ this is the ordinary
augmentation sequence. Each middle summand is induced from
$H\cong W$.

Here is a direct check of the sequence. Simplex cycles generate
$M_{\Z}(W)$. Given an affine basis, sum over all its orderings
with their signs, taking for each ordering the flag of affine
spans of the successive prefixes. This gives a cycle by adjacent
cancellations. To see integral generation, use the complement
calculation at a point. Appending this point to a basis of
a complementary affine hyperplane picks out just its cycle
in the quotient, up to sign. Induct from a point.

Read a cycle on $E$ at its last proper flat whenever that flat
is a section, and project the preceding flag to $W$.
This gives a map to the middle term because the remaining face
equations are precisely the cycle equations on the section.
Lift a simplex of $W$ to a section and change the lift of
just one vertex. The union of the two lifts is an affine
basis of $E$. Only two facets are sections, so its cycle
maps to the difference of the given cycles in the two
coordinates, up to sign. Arbitrary changes of section follow
one vertex at a time. Thus the image contains the entire
augmentation kernel. The kernel is saturated and has rank
$(p^a-1)s_{a-1}=s_a$. This proves exactness independently.

\section{Integral restriction and saturation}\label{sec:integral}
Write $\ZZ=\Z_{(p)}$ for the localization at $p$ and reduce modulo
$p$ to $\F_p$. We use actual integral permutation lattices.

\begin{lem}\label{lem:lift}
Let $T$ be a finite $p$-group. Let $C$ be a finite direct sum
of bounded complexes of permutation $\ZZ T$-lattices, each with
free homology in a common degree only. Suppose that, after reduction,
at each $V\le T$ the local homologies of the complexes together
are concentrated in at most one degree. Between any two of the
homologies, every equivariant map after reduction lifts to an
equivariant map over $\ZZ$.
\end{lem}
\begin{proof}
Use the endomorphism complex of $C$, including the off-diagonal
blocks. It has free homology concentrated in degree zero, the
endomorphism lattice of the homology, by splitting the underlying
complexes over the base ring. The same description holds after
reduction. The cancellation proof of Proposition~\ref{prop:local}
can be made over $\ZZ$. Indeed equivariant maps between permutation
lattices reduce onto equivariant maps, by orbit sums in the permuted
matrix basis. The assertion is inherited by pairs of direct summands
by sandwiching with the projections. At each step lift the left
or right inverse obtained over $\F_p$. Its composite with the
differential is invertible since it is the identity modulo $p$.
Correct by the inverse and cancel. The remaining terms are
again summands of permutation lattices. At the end the degree-zero
homology is such a summand, so its fixed points surject onto the
fixed points after reduction, again by orbit sums. This gives
the required maps on taking blocks.
\end{proof}

\begin{prop}\label{prop:integral}
The decomposition \eqref{eq:restriction} holds over $\ZZ$, with
$L_{n,\ZZ}$ and $M_{\ZZ}(V)$ in place of their reductions.
\end{prop}
\begin{proof}
For the left side take $C_n^\vee|_T$ \emph{without} the sign twist.
For each summand on the right take $\Ind_V^T K_{V,n/|V|}$
over $\ZZ$. All are complexes of permutation lattices, and the
local degrees agree as in the proof of Theorem~\ref{th:marks}.
The global homology on the left is $\Res_T(L_{n,\ZZ}\otimes\sgn_n)$.
On the right the orientation of the dual spheres is
$\sgn_n|_V$, since there are $n/|V|$ regular orbits.
Thus the whole right hand homology has the same additional
twist, by the tensor identity. Modulo $p$ the twists are trivial
on $T$ and Theorem~\ref{th:marks} supplies an isomorphism.
By Lemma~\ref{lem:lift} it lifts to a map, necessarily invertible
by reduction. Twist both sides by the sign. Each lifted summand
is indecomposable since its reduction is so. This handling of the
common twist matters at $p=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:smith-intro}]
For $V\ne1$ the affine lattice has no translation-invariant vectors.
Indeed an invariant top chain is constant on each of the point
orbits for a given direction flag, whereas the line sums vanish
on cycles. In characteristic zero each such constant must be
zero. Inducing to $T$ preserves the absence of invariants by
reciprocity. The remaining terms in Proposition~\ref{prop:integral}
are free, and the norm maps each regular lattice onto its
invariant line. Hence the norm maps the Lie lattice onto its
invariants over $\ZZ$ for $T$.

For a subgroup $H$ take $T$ Sylow in $H$. If $x$ is $H$-invariant,
over $\ZZ$ write $x=\Tr_1^T z$. Then
$[H:T]x=\Tr_T^H x=\Tr_1^H z$. The index is a unit. This works
at every prime, proving the integral equality.

Identify $\Z[H\backslash\Symn]$ with $(\Z\Symn)^H$ by coset
sums $\sum_{h\in H}hg$. Right multiplication by $\omega_n$ has
image $\Tr_1^H L_{n,\Z}$. The rational image intersected with
this lattice is $L_{n,\Z}^H$, since $L_{n,\Z}$ is saturated
in $\Z\Symn$ by the word basis. This proves the equivalence
and the assertion for permutation lattices by orbit decomposition.
Left modules give the same Smith factors by transposing the
operator on the dual right module.

For a signed orbit replace the coset sums by
$\sum_{h\in H}\chi(h)hg$, with $\chi:H\to\{1,-1\}$.
A vector in the saturation is a $\chi$-eigenvector $x$ in the
Lie lattice. For nontrivial $\chi$, write $x=\Tr_1^{\ker\chi}z$
by the unsigned assertion. Then the signed norm of $z$ is $2x$.
Thus the nonzero factors divide two, including the trivial
character case. Modulo two the signs disappear, so the number
of ones is exactly the rational rank of the unsigned operator.
\end{proof}

\begin{cor}\label{cor:rankperm}
Over $\ZZ$, every equivariant homomorphism in either direction
between $L_{n,\ZZ}$ and a $p$-permutation lattice for a subgroup
of $\Symn$ factors through a projective lattice.
\end{cor}
\begin{proof}
On restriction to a Sylow subgroup $T$ take a permuted basis of
the other lattice. For each orbit the relevant maps are described
by invariants of the stabilizer on the Lie lattice or its dual.
The same norm argument applies to the dual, since each nontrivial
inducing lattice of Proposition~\ref{prop:integral} has no rational
invariants in its dual either. Explicitly, a map out of a
permutation orbit is determined by its value at one point,
and if that value is a stabilizer norm the map is the $T$-norm
of a map supported at that point. Use duality for the other
direction. Transfer to the full subgroup and divide by the
Sylow index as above. The trace test also works over $\ZZ$.
\end{proof}

\paragraph{Checking the norm without an integral splitting.}
For a $p$-subgroup $T$ the rational trace of $g\in T$ on $L_n$
is $(n-1)!$ at the identity, $-y_1$ on the elements of cycle
type $p^u$ when $n=pu$, and zero otherwise. Indeed the alternating count
of the fixed partition flags computes the rational trace up to the
global degree and sign twist. The alternating count itself is the Euler characteristic
of the fixed flag complex computed over $\F_p$.
Proposition~\ref{prop:fixed} leaves only the two possible nonzero cases.
For $g$ of type $p^u$ the three signs come from the global degree,
the local degree and the letter permutation, respectively.
Their product is $(-1)^{n-1+u+n-u}=-1$. Averaging and using
\eqref{eq:sylow-intro}, the dimension of the rational invariants
is exactly the number of free summands in the modular restriction.
This is the rank of the modular norm. Indeed it has rank one
on each regular summand and vanishes on the other summands by
the line sums in Lemma~\ref{lem:affine} and induction. Since the invariant lattice is saturated,
equality of ranks after reduction gives surjectivity of the
norm over $\ZZ$. This argument is also valid if $p\nmid n$,
with no terms of that type.

\subsection{Actions on sections of subgroups}\label{sec:quotients}
Here is a closure property that will also be useful in positive
cohomological degrees. Take $K\triangleleft H\le\Symn$. Form
$X=L_{n,\ZZ}^K$, with its $H/K$ action. Over $k$ use
$X_k=N_K L_n$, which is the reduction followed by scalar extension,
by Theorem~\ref{th:smith-intro}. In general this choice differs
from the entire space of invariants over $k$.

\begin{prop}\label{prop:quotients}
On every $p$-subgroup $T$ of $H/K$, $X$ is a direct sum of lattices
$\Ind_D^T M_{\ZZ}(D)$ for elementary abelian $D\le T$, including $1$.
The analogous statement holds for $X_k$. If $H$ is itself a
$p$-group and $T=H/K$, each term $\Ind_V^H M_{\ZZ}(V)$ in
\eqref{eq:restriction} contributes
\[
    \big(\Ind_D^T M_{\ZZ}(D)\big)^{\oplus e(b,r)},\qquad
    D=VK/K,\quad b=\dim V,\quad r=\dim D,\quad
    e(b,r)=\prod_{j=r}^{b-1}(p^j-1).
\]
Here the empty product is one.
\end{prop}
\begin{proof}
For the last assertion a $K$-invariant vector on $H/V$ has
one independent value in $M_{\ZZ}(V)^{V\cap K}$ for each
coset in $(H/K)/D$. The stabilizer of the identity coset
acts on that value through $V/(V\cap K)$. Apply
Theorem~\ref{th:invariants}. For general $H$ replace it with
the preimage of $T$ and take a Sylow subgroup $P$ there.
It maps onto $T$. Set $J=P\cap K$. The inclusion of
$X$ into $L_{n,\ZZ}^J$ splits for $T$ by
$[K:J]^{-1}\Tr_J^K$, since $P$ normalizes both $J$ and $K$.
Apply the $p$-group case to $P,J$.

Each indicated type for $T$ reduces to an indecomposable by
the argument of Theorem~\ref{th:marks}, which uses only the
abstract inclusion $D\le T$ for this assertion. Its endomorphism
ring over $\ZZ$ is local. Indeed a nonunit stays a nonunit
upon reduction by the determinant test, so either an endomorphism
or its complement is a unit. Krull--Schmidt therefore applies
to the displayed finite sum and its direct summands. To see the
last point directly, write a summand and its complement as sums
of indecomposables by rank. Given a term with local endomorphism
ring on the other side, the identity on it is a sum of composites
through these indecomposables. One composite is a unit. Split off
the resulting common term and continue. Reduction now proves
the field version.
\end{proof}

\subsection{Lifting from the reduced complexes alone}\label{subsec:lift}
Lemma~\ref{lem:lift} has a stronger form. One can omit the freeness
and concentration hypotheses over $\ZZ$. We give the argument
because the two steps separate a question about complexes from
one about equivariance.

\begin{lem}\label{lem:errors}
Let $R$ be a commutative ring with a surjection onto a field
reflecting units. Let $(C,d)$ be a bounded complex of finite free
$R$-modules. Suppose its reduction has homology concentrated in
degree $n$, possibly zero. There is a chain idempotent supported in
degree $n$ and homotopic to the identity. In particular the homology
is finite projective and formation of homology commutes with
arbitrary change of scalars.
\end{lem}
\begin{proof}
Split the reduced complex over the field. Lift a contracting
homotopy off its homology to a degree-one map $h$, and lift the
remaining projection to a matrix $e$ supported in degree $n$.
We need no idempotence of $e$. Since $A=dh+hd+e$ reduces to the
identity, its determinant is a unit. Write $z=A^{-1}$.
Both maps preserve degrees and
\[
                   dz-zd=z(ed-de)z.
\]
For $F(t)=1-dt-td$ we get
\[
 \begin{aligned}
 F(hz)&=ez+hz(ed-de)z,\\
 F(zh)&=ze-z(ed-de)zh.
 \end{aligned}
\]
The first degree-zero map has output in degrees $n,n+1$, the
second in degrees $n,n-1$. Thus $r=F(hz)F(zh)$ is supported
in degree $n$. Each factor commutes with $d$, and
$F(t)F(u)=F(t+F(t)u)$, so $r$ is homotopic to the identity.
Now $dr=rd=0$ since the two equal maps take values in different
degrees. Sandwiching the homotopy equation by $r$ gives $r^3=r^2$.
Consequently $r^2$ is the required idempotent. Its image, with
zero differential, is a direct summand and a homotopy model for
$C$. These identities survive any scalar extension.
\end{proof}

\begin{prop}\label{prop:residue-lift}
Let $T$ be a finite $p$-group. Take two bounded complexes of
permutation $\ZZ T$-lattices. Suppose that at every $V\le T$,
including $1$, the two termwise Brauer quotients after reduction
have homology in a common degree, allowed to depend on $V$.
Zero homology is permitted. Every prescribed equivariant map
between the reduced homologies lifts to an equivariant map between
the homologies over $\ZZ$. An isomorphism lifts to an isomorphism.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:errors} to each complex at the trivial
subgroup. The homologies are free since $\ZZ$ is local.
Lemma~\ref{lem:lift} applies, and invertibility is detected modulo
$p$. The homotopy in Lemma~\ref{lem:errors} need not be equivariant.
\end{proof}

\paragraph{An alternative proof by counting endomorphisms.}
The formal lifting argument takes a different route after
Lemma~\ref{lem:errors}. Take the direct sum of the two complexes,
write $M$ for its integral homology over $\ZZ$, and put
$\bar M=M/pM$. For $g\in T$ let $e(g)$ be the alternating count
of the basis cells fixed by $g$. In this count, each basis cell
of degree $j$ carries weight $(-1)^j$. We claim
\begin{equation}\label{eq:two-counts}
 |T|\dim_{\F_p}\End_{\F_p T}(\bar M)
   =\sum_{g\in T}e(g)^2
   =|T|\dim_{\mathbb Q}\End_{\mathbb Q T}(\mathbb Q\otimes_{\ZZ}M).
\end{equation}
Indeed $\End_{\F_p}(\bar M)$ has a permuted basis by
Proposition~\ref{prop:local}. The number of basis vectors fixed
by $g$ is the dimension of its Brauer quotient at $\langle g\rangle$.
By \eqref{eq:endo} this is the square of the dimension of the
local homology, hence $e(g)^2$. Counting orbits gives the first
equality as an identity of integers, even in characteristic two.
For the second, the rational homology character at $g$ equals
$e(g)$ up to the common degree sign. The same sign occurs at
$g^{-1}$ and $e(g^{-1})=e(g)$. Average the character of the
endomorphism space.

The inclusion of the equivariant endomorphisms in the full
endomorphism lattice is saturated, being defined by linear
equations. Reduction therefore gives an injection into the
modular equivariant endomorphisms. By \eqref{eq:two-counts} it is
onto. Taking an off-diagonal block lifts the specified map.
This proof only compares the two counts. It also works if
the rational homology character at $g$ differs from the local
dimension by a common sign on the two summands, unchanged on
inversion. For Proposition~\ref{prop:integral} this is how the
formal argument handles the orientation at $p=2$.

\section{Monomial actions and the orbit rule}\label{sec:monomial}
Let $c$ be an $n$-cycle, and fix a primitive complex $n$-th
root $\xi$. In a monomial basis the action of $c$ permutes the
basis lines. For an orbit $B$ of length $\ell_B$ put
$d_B=n/\ell_B$ and let $\alpha_B$ be the product of its
coefficients around the orbit. Call $B$ admissible if
$\alpha_B=\xi^{\ell_B}$. We use the same convention for right
modules.

\begin{thm}\label{th:monomial}
Let $\mathcal O=\Z[\mu_m]$ be the cyclotomic integer ring generated
by the $m$-th roots of unity. Suppose a finite free $\mathcal O$-module
$U$ has a monomial $\Symn$-action with coefficients in $\mu_m$.
The rank of $\omega_n$ over the fraction field is the number of
admissible orbits of $c$. As an $\mathcal O$-module the torsion of
its cokernel is
\begin{equation}\label{eq:cyclo}
  \bigoplus_{B\ \mathrm{admissible}}\quad
  \bigoplus_{\substack{p\text{ prime}\\p\mid d_B}}
               \mathcal O/(1-\zeta_p),
\end{equation}
where $\zeta_p$ now denotes a primitive $p$-th root of unity.
For an admissible $B$ one has $d_B\mid m$. The formula specifies
the local elementary divisors without assuming that $\mathcal O$
is a principal ideal domain.
\end{thm}

For a signed permutation basis over $\Z$ this has a particularly
simple form. Each orbit of length $n$ contributes a $1$. Each
orbit of length $n/2$ with product $-1$ contributes a $2$.
There are no other nonzero Smith factors. For general $m$,
on restricting scalars to $\Z$ each $p$ in \eqref{eq:cyclo}
contributes $\varphi(m)/(p-1)$ elementary divisors $p$,
since $\mathcal O/(1-\zeta_p)$ is killed by $p$ and has
that dimension over $\F_p$. This follows also from
$\prod_{i=1}^{p-1}(1-\zeta_p^i)=p$ and the fact that the
factors are associates.

\subsection{Rational rank}
For a complex representation, the rank of $\omega_n$ is the
multiplicity pairing with $L_{n,\mathbb C}$ by
Lemma~\ref{lem:rank}. The latter module is induced from a
primitive character of $\langle c\rangle$ by the classical
Klyachko theorem \cite{K}. Thus the rank is the multiplicity
of $\xi$ for $c$, which gives precisely the orbit count
since the polynomial of one orbit is $z^{\ell_B}-\alpha_B$.

For completeness this character calculation also follows from
Section~\ref{sec:flags}. If the cycles of a permutation have
unequal lengths, the invariant partition lattice gives zero
reduced Euler characteristic by the transversal argument.
For cycle type $d^t$ the transitive interval is the divisor
lattice of $d$, with M\"obius number $\mu(d)$. The $d^{t-1}$
transversals and the factor $\Pi_t$ give
$d^{t-1}\mu(d)(-1)^{t-1}(t-1)!$ for the alternating trace on
$C_n$. The single homology degree and the sign twist multiply
by $(-1)^{n-1+n-t}$, giving $d^{t-1}\mu(d)(t-1)!$.
For $d=1$ or $t=1$ use the single nontrivial interval,
with the one-element convention when $n=1$.
This is the induced character, since the centralizer order is
$d^t t!$ and the sum of primitive $d$-th roots is $\mu(d)$.

\paragraph{A direct map to the eigenspace.}
The formal proof instead constructs inverse maps. Work over a
characteristic-zero field containing $\xi$, take
$c=\zeta_n$ in \eqref{eq:dynkin} (use $c=1$ when $n=1$), and
write $\operatorname{maj}(w)$ for the sum of the descent positions
of the word of images of $w$. Put
\[
 D=\omega_n/n,\qquad
 K=\frac1n\sum_{w\in\Symn}\xi^{-\operatorname{maj}(w)}w,\qquad
 P=\frac1n\sum_{i=0}^{n-1}\xi^{-i}c^i .
\]
We show that on every left representation $K$ identifies the
image of $D$ with the $\xi$-eigenspace of $c$, with inverse $D$.

The useful identity allows a separate weight at each position,
\begin{equation}\label{eq:weighted-descent}
 \omega_n\sum_{w\in\Symn}\Big(\prod_{i:\,w_i>w_{i+1}}q_i\Big)w
       =\Big(\prod_{i=1}^{n-1}(1-q_i)\Big)\omega_n .
\end{equation}
Indeed, the words $\sigma$ in $\omega_n$ are obtained by putting
a subset of $2,\ldots,n$ in decreasing order before $1$, and the
remaining letters in increasing order afterwards. Each letter put
on the left costs one minus sign. To read the coefficient at $w$
on the left of \eqref{eq:weighted-descent}, test the descents of
$\sigma^{-1}w$. For adjacent letters of $w$, only the side chosen
for the larger letter matters. In an ascent there is a descent
after applying $\sigma^{-1}$ precisely when this letter is put on
the left. In a descent the condition is that it be put on the
right. An unused choice cancels. Thus each letter greater than $1$
must be the larger neighbor on exactly one edge. This forces $w$
to decrease to $1$ and then increase, since an interior peak
uses its choice twice. The factors are $1-q_i$ on ascents and
$q_i-1$ on descents, as asserted.

Taking $q_i=\xi^{-i}$ gives $DK=D$, since the product is $n$.
Left multiplication by $c$ subtracts one cyclically from the
letters and raises the major index by one modulo $n$.
Thus $cK=\xi K$ and $PK=K$. In the left regular representation
the idempotents $D,P$ have the same rank, since both have identity
coefficient $1/n$. Hence $D$ maps the image of $P$ bijectively
onto that of $D$, with inverse $K$ there. In particular $KP=P$
in the group algebra. The identities give the asserted inverse
maps in every representation. Dualizing gives the row convention
for right modules.

\subsection{The affine character lattice}
Let $R$ be the localization of $\mathcal O$ at a prime above $p$
with $p\mid m$. For a character $\chi:J\to\mu_m$ write
\[
   X^\chi=\{x:gx=\chi(g)x\text{ for }g\in J\},\qquad
   N_{J,\chi}=\sum_{g\in J}\chi(g)^{-1}g .
\]
For additive groups we use the same notation.

\begin{lem}\label{lem:fourier-aff}
Let $E=\F_p^a$ and let $\chi$ be a nontrivial character of $E$.
Write $\chi(x)=\zeta_p^{\ell(x)}$ for a nonzero linear form
$\ell$, and put $A=\ell^{-1}(1)$. Then
\[
       M_R(E)^\chi\cong M_R(A),\qquad
       N_{E,\chi}M_R(E)=(1-\zeta_p)M_R(E)^\chi ,
\]
where $M_R(A)$ denotes the top affine homology of the affine space
$A$. In particular the character lattice has rank $s_{a-1}$.
\end{lem}
\begin{proof}
Put $K=\ker\ell$ and $C=E/K$. By Theorem~\ref{th:invariants}
\[
    N_K M_R(E)=M_R(E)^K\cong I_R(C)\otimes M_R(A),
\]
where $I_R(C)$ is the augmentation ideal. Indeed
$\St(E,K)$ is the affine homology for the hyperplane
$\ell=1$, and $E/K$ acts trivially on this factor. This also
holds for $a=1$ by inspection.

The weighted norm factors through the ordinary $K$-norm, so
it suffices to compute in $I_R(C)$. The eigenline in $R[C]$
has basis $\sum_{c\in C}\chi(c)^{-1}c$, already in $I_R(C)$.
The coefficient of this vector in the weighted norm of
$1-c$ is $1-\chi(c)$. These elements generate $(1-\zeta_p)$.
The computation is equivariant for the linear stabilizer
of $\ell$, which acts trivially on $C$.
\end{proof}

\subsection{From translations to arbitrary stabilizers}
\begin{proof}[Proof of Theorem~\ref{th:monomial}]
Transposition reduces the assertion to right modules. On the right
dual of a left module use $(f\cdot g)(v)=f(gv)$. The cycle
orbits reverse their order and keep their return products.
For one
$\Symn$-orbit of lines let $H$ be a line stabilizer and $\chi$
its character. As in the signed case, the orbit lattice identifies
with $N_{H,\chi}\mathcal O\Symn$, and the torsion in question
is the saturation quotient
\begin{equation}\label{eq:torsion}
                   L_{n,\mathcal O}^\chi /
                   N_{H,\chi}L_{n,\mathcal O}.
\end{equation}
Indeed the eigenlattice in the group ring has one weighted sum
basis vector per coset, and the Lie lattice is saturated there
by the word basis.

Localize at any prime above $p$ and let $T$ be Sylow in $H$.
For $X=L_{n,R}$ the quotient $X^\chi/N_{H,\chi}X$ is a direct
summand of $X^{\chi|_T}/N_{T,\chi|_T}X$. Use inclusion and the
weighted transfer
$\sum_{gT\in H/T}\chi(g)^{-1}g$, divided by the unit $[H:T]$.
Both maps preserve norm images by coset expansion. On a summand
$\Ind_V^T M_R(V)$ of Proposition~\ref{prop:integral}, evaluation
in the identity coset identifies the latter quotient with
\[
                 M_R(V)^{\chi|_V}/N_{V,\chi|_V}M_R(V).
\]
Indeed an eigenvector is determined freely by its coefficient
in that coset subject to the $V$-equations, and applying the norm
to a vector supported there gives the $V$-norm at that coordinate.
Other cosets give the same image.

For $V=1$ this quotient vanishes, as it does for $V\ne1$ with
trivial restricted character by the line sums. Thus if $p\nmid m$
there is no torsion here. Otherwise Lemma~\ref{lem:fourier-aff}
makes the Sylow quotient free over $R/(1-\zeta_p)$.
Its direct summand is free over that local ring too. This last
point rules out smaller exponents even when $p^2\mid m$.

It remains to count its rank over that ring. Remove the
$p$-primary part of every monomial coefficient, obtaining a
monomial action with the same reduction at the chosen prime.
For this action the preceding argument gives no local torsion,
so its ordinary rank is the common rank after reduction. The
rank lost from the original ordinary rank counts exactly the
copies of $R/(1-\zeta_p)$. In the orbit rule, removing the
$p$-part preserves admissibility for $p\nmid d_B$, since
$\alpha_B^{d_B}=1$. For $p\mid d_B$ the modified coefficient
cannot have order $d_B$. Thus one copy occurs for each admissible
$B$ with $p\mid d_B$. Reassembling the primary components gives
\eqref{eq:cyclo}.
\end{proof}

\subsection{A general form of the saturation argument}\label{subsec:stable}
The passage to \eqref{eq:torsion} has a version which does not
require a monomial basis. It explains the appearance of a
transfer quotient in the formal proof.

\begin{prop}\label{prop:stable}
Let $G$ be finite, $R$ a characteristic-zero domain, $A=RG$,
and $w\in A$ such that $L=Aw$ is saturated in $A$ over $R$.
Let $V$ be a left $A$-module projective over $R$. For the dual
operator $w^*:V^*\to V^*$, $V^*=\Hom_R(V,R)$, one has
\[
 \operatorname{tors}_R\operatorname{coker}(w^*)
 \ \cong\ \Hom_A(V,L)\big/\Tr_1^G\Hom_R(V,L).
\]
\end{prop}
\begin{proof}
Extraction of the identity coefficient identifies $\Hom_A(V,A)$
with $V^*$. Its inverse sends $\lambda$ to the map
$v\mapsto\sum_g\lambda(g^{-1}v)g$. Under this identification
$w^*$ is right multiplication by $w$ on the values of a map.
Its image is exactly the transfer on the right. Indeed every
$A$-map to $A$ is a transfer, as the inverse formula shows, and
every $R$-map to $L$ lifts through $A\to L$ by projectivity over
$R$. Now $\Hom_A(V,L)$ is saturated in $\Hom_A(V,A)$, and its
quotient by the transfer image is killed by $|G|$. This identifies
it with the saturation of the image and proves the formula.
\end{proof}

For the Dynkin element the rooted-word projection gives the
required saturation. If $V$ is monomial, evaluation on a line in
each orbit recovers the stabilizer calculation of
\eqref{eq:torsion}. Passing from the dual operator to the original
one uses the equality of elementary divisors for a matrix and its
transpose locally. The global identification concerns torsion
modules.

\section{Integral cohomology in every positive degree}\label{sec:higher}
The sequence \eqref{eq:recursion} controls extensions between
torsion groups, as well as their orders.

\begin{thm}\label{th:torsion}
Let $K\triangleleft H\le\Symn$. Take $\mathcal O=\Z[\mu_m]$,
and let $U$ be a finite free monomial $\mathcal O$-module for $H/K$
with coefficients in $\mu_m$. For every $i>0$ the finite group
\[
           H^i\big(H/K,L_{n,\mathcal O}^K\otimes_{\mathcal O} U\big)
\]
has square-free exponent. At a prime over $p$ its nonzero cyclic
elementary summands over the local ring $R$ are copies of
$R/(p)$ and, when $p\mid m$, possibly $R/(1-\zeta_p)$.
In particular $H^i(H,L_{n,\Z})$ has elementary abelian
$p$-primary part for every $p$.
\end{thm}

Square-free refers to the exponent of the additive group. Each
$p$-primary part is killed by $p$. Neither local factor in the
theorem is required to have length one in a ramified ring.

For comparison, Arone and Kankaanrinta \cite{AK} compute mod $p$
\emph{homology} of Young subgroups with coefficients in $\Lie(n)$.
Over a field the dual of that homology is cohomology in the same
degree with the \emph{dual} module. In the untwisted integral case,
the universal coefficient sequence identifies $H^i(H,L_{n,\Z})$,
$i>0$, with the $\mathbb Q/\Z$-dual of the torsion subgroup of
$H_{i-1}(H,L_{n,\Z}^{\vee})$. Indeed a finite-rank free resolution
in each degree gives dual complexes, and positive-degree homology
is finite. The distinction includes the torsion qualification in
degree zero of homology. We use no modular self-duality of $L_n$.

For a lattice of invariants we take invariants in characteristic
zero before reduction. We give multiplicities on elementary
abelian groups, hence on any $p$-group where the source
multiplicities are known.
Write
\[
       P_a(z)=\prod_{j=0}^{a-1}\left(p^j+\frac{z}{1-z}\right).
\]
\begin{thm}\label{th:higher}
For $E=\F_p^a$ the series of dimensions of $H^i(E,M(E))$
over $k$, including $i=0$, is $P_a(z)$. Thus for $T\le\Symn$
a $p$-group,
\begin{equation}\label{eq:allcohom}
      \sum_{i\ge0}\dim H^i(T,L_n)\,z^i
        =\sum_{[V]\in\mathcal E(T)/T} m_T(V) P_{\dim V}(z).
\end{equation}
Suppose $a>0$ and let $R$ be the localization of $\mathcal O$
at a prime above $p$. For $H^i(E,M_R(E)\otimes_R R_\chi)$
in positive degrees, write $F(z),G(z)$ for the multiplicity
series of $R/(p)$ and $R/(1-\zeta_p)$ respectively. Here
$R_\chi$ is a one-dimensional character lattice. For $\chi\ne1$
its values already give a primitive $p$-th root in $R$. When
$G=0$ the second type is omitted, even if $R$ has no such root.
Then
\[
\begin{array}{c|cc}
 & F(z)&G(z)\\ \hline
 \chi=1&\displaystyle\frac{zP_a(z)}{1+z}&0\\[5pt]
 \chi\ne1&\displaystyle\frac{z((1-z)P_a(z)-s_{a-1})}{1+z}
       &\displaystyle\frac{z^2P_a(z)}{1+z}.
\end{array}
\]
When $p=2$ add the two columns. The rank-zero group has
no positive-degree cohomology.
\end{thm}

\begin{proof}
First consider a line $B\le E$ on which $\chi$ is trivial.
Use $W=E/B$, $b=|W|$, $A=M_R(W)\otimes R_\chi$,
where the character has descended to $W$.
In \eqref{eq:recursion} tensor by $R_\chi$.
There is a noncanonical isomorphism of $R$-modules
\begin{equation}\label{eq:derived}
\begin{split}
 H^i(E,M_R(E)\otimes R_\chi)\cong{}&
 H^i(W,A)^{\oplus(b-1)}
    \oplus\bigoplus_{j\ge0} H^{i-1-2j}(W,A/pA).
\end{split}
\end{equation}
Negative degrees in this equation give zero.

To prove it, choose a splitting $E=W\times B$. Use the tensor
product of a finite-rank-in-each-degree free resolution over
$R[W]$ with the cyclic periodic resolution over $R[B]$.
Let $C$ be the cochains for $W$ with coefficients $A$.
For $E$ with coefficients $A$ the cochain complex is
\[
        C\otimes_R (R\xrightarrow{0}R\xrightarrow{p}R
                       \xrightarrow{0}R\xrightarrow{p}R\longrightarrow\cdots).
\]
Inflation is the inclusion in the row of cyclic degree zero.

For each complement $D$ to $B$, inflate $C$ and then send
the coefficient to the constant family on $E/D$. This is a
quasi-isomorphism to the cochain complex for that middle
summand. Indeed the Shapiro isomorphism in the reverse direction
is restriction to $D$ followed by evaluation at the identity
coset. Its composite with the stated map is the isomorphism
from $D\cong W$. On restricting the tensor resolution to $D$,
projection by the cyclic augmentation is a comparison of free
$D$-resolutions lifting the identity under this identification.
All complements use the \emph{same} inflation.
In particular the map from the resulting $b$ copies of $C$
to the displayed target is at the cochain level $p$ times
summation into row zero.

Take the mapping fibre, that is, $\operatorname{Cone}[-1]$ in
cohomological indexing. It computes the kernel term of
\eqref{eq:recursion}, since the original map of cochain complexes
is degreewise onto. Replacing the middle complex by the preceding
quasi-isomorphism preserves this computation by the long exact
sequence. After changing basis in the $b$ copies one obtains
$b-1$ unchanged copies of $C$ and copies of
\[
               C\otimes_R (R\xrightarrow{p} R)
\]
with the two rows in degrees $2j,2j+1$, $j\ge0$.
The first pair uses the summation map. All others come from the
positive cyclic degrees of the target. Each pair is
quasi-isomorphic to $C/pC$ placed with its first term in
degree $2j+1$, since the terms of $C$ are free.
This proves \eqref{eq:derived} without a splitting assumption
on an extension of two cohomology groups.

Over $k$ take the trivial character. The same calculation makes
all the $p$-maps zero. Each step multiplies the dimension series
by $b+z/(1-z)$, starting with $1$. This gives $P_a$.
Use \eqref{eq:restriction} and Shapiro to get \eqref{eq:allcohom}.

For a trivial character over $R$, use \eqref{eq:derived}
inductively. All positive groups are sums of $R/(p)$, since
the untwisted calculation comes by flat base change from
$\ZZ$ and $A/pA$ then comes from $\F_p$. For $a>0$ there are
no invariants. Reducing at the maximal ideal and using the
universal coefficient sequence gives $P_a=(1+z^{-1})F$.

For a nontrivial character start in rank one. The twisted
augmentation sequence gives a free invariant line, and in
positive degrees a single $R/(1-\zeta_p)$ in each even degree
and zero in odd degree. Indeed the middle term is free over
the group ring and on the character line the two cyclic
differentials are alternately a unit times $1-\zeta_p$ and zero.
For $a>1$ choose $B$ in the kernel and apply \eqref{eq:derived}.
The universal coefficient sequence for $C/pC$ splits as
$R$-modules, noncanonically, by elementary divisors over the
discrete valuation ring $R$. Thus in degree $i$ one gets
$H^i(W,A)/p$ and $H^{i+1}(W,A)[p]$. Both types of torsion
survive unchanged in these two operations, since both are
killed by $p$. The free invariants contribute only a term
of type $R/(p)$. Consequently the series $G$ of the second
type is multiplied in one step by
\[
            b-1+\frac{z}{1-z^2}(1+z^{-1})=b+\frac{z}{1-z}.
\]
It starts with $z^2/(1-z^2)$. Reduction at the maximal ideal
removes the character, giving
$P_a=s_{a-1}+(1+z^{-1})(F+G)$ by Lemma~\ref{lem:fourier-aff}
applied to $\chi^{-1}$.
These identities give the displayed formulas, counting
the two types together when $p=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:torsion}]
Work at a prime over $p$. Restrict to a Sylow subgroup of $H/K$.
Split the restriction of $U$ into orbits of lines.
For an orbit with stabilizer $J$ and character $\chi$, the tensor
identity and Shapiro reduce the calculation to $J$ acting on
$L_{n,R}^K\otimes R_\chi$. Apply Proposition~\ref{prop:quotients}
to $J$ itself, and use the tensor identity and Shapiro once more.
We are left with Theorem~\ref{th:higher} for individual
characters. Restriction followed by corestriction multiplies
by the Sylow index, so the original localized cohomology
is a direct summand. Uniqueness of elementary divisors gives
the assertion. In positive degrees the groups are finitely
generated and killed by the group order.
\end{proof}

\paragraph{Two explicit consequences.}
For $i>0$ and a $p$-subgroup $T$ the integral group
$H^i(T,L_{n,\Z})$ is a sum of copies of $\Z/p$.
Their number is
\[
       \sum_{\substack{[V]\in\mathcal E(T)/T\\V\ne 1}}
       m_T(V)\,[z^i]\,\frac{zP_{\dim V}(z)}{1+z}.
\]
Indeed one may work at $p$ and apply
Proposition~\ref{prop:integral} and Shapiro. Rank zero contributes
nothing in positive degrees. For a nontrivial twist on the affine
source of rank two one has
$(1-z)P_2(z)-(p-1)=1/(1-z)$. Thus for $j\ge0$ the pairs
$([z^i]F,[z^i]G)$ are $(1,j)$ at $i=2j+1$ and $(0,j+p)$
at $i=2j+2$. At two these give $\lfloor i/2\rfloor+1$ copies of
$R/(2)$ in each positive degree.

\subsection{The first cohomology group}
For any $H\le\Symn$ we now have
\[
 \dim_{\F_p} H^1(H,L_{n,\Z})_{(p)}=
     \dim_{\F_p} L_{n,\F_p}^H - \rank_{\Z} L_{n,\Z}^H
\]
by the coefficient sequence for multiplication by $p$ and
Theorem~\ref{th:torsion}. For a $p$-subgroup $T$ the answer is
$\sum_{[V]\ne[1]}m_T(V)p^{\binom{\dim V}2}$, since only
the free summands have integral invariants. This gives
$16585$ for the Sylow subgroup in the degree-sixteen example.

For a composition $\alpha$ of $n$ let $\sym_\alpha$ be the
Young subgroup and $w(\alpha)$ the rank of the free Lie algebra
in multidegree $\alpha$.
\begin{cor}\label{cor:young}
There is an additive group isomorphism
\[
 H^1(\sym_\alpha,L_{n,\Z})
 \ \cong\ \bigoplus_p
  (\Z/p)^{\oplus \sum_{j\ge1,\,p^j\mid\alpha}w(\alpha/p^j)} .
\]
Divisibility is coordinatewise. In particular for $\Symn$
the answer is $\Z/p$ if $n$ is a positive power of $p$,
and zero otherwise.
\end{cor}
\begin{proof}
Over a field, polarize associative words by replacing the
$\alpha_i$ occurrences of each letter with distinct marked copies
in all ways. This identifies the multidegree with the multilinear
invariants by taking the word basis to orbit sums.
It preserves and reflects primitivity for the coproduct with
primitive letters. Indeed fixing the subsets of marked letters
on the two sides of a split gives the polarization on both
sides of the corresponding multidegree component of the coproduct.
No factorial is divided out.

By the Poincar\'e--Birkhoff--Witt theorem the ordered products of
a multihomogeneous Lie basis are a basis of the tensor algebra.
Its coproduct on these products has the ordinary binomial
coefficients, since subsequences remain ordered. The pair of
subproducts determines the original multiplicities. Hence
primitives are exactly the span of the Lie basis in characteristic
zero and of its $p^j$-th powers, $j\ge0$, in characteristic $p$.
Here all interior binomial coefficients vanish modulo $p$ exactly
at powers of $p$, by expanding $(1+X)^m$ in base $p$.
The ordinary Lie dimensions are independent of the field, also by
comparing the multigraded series of ordered products inductively.
In multilinear degree the extra powers cannot occur.
Thus the excess of modular invariants over characteristic zero
is precisely the indicated sum. For a single letter only degree
one has positive Lie dimension.
\end{proof}

\paragraph{An alternative to the ordered-product argument.}
The formal proof uses elimination in each bounded multidegree.
Choose a letter $x$. Replace the remaining alphabet by the letters
$y_i=(\operatorname{ad}x)^i y$ for $y\ne x$ and $i\ge0$.
The products of these letters followed by a power of $x$ are a
basis of the associative algebra. In fact, with $x$ first in the
alphabet, their leading words are the concatenated blocks $x^iy$
followed by the terminal run of $x$'s. These parse uniquely and
the change of basis in each finite degree is unit triangular.
All $y_i$ are primitive. As coalgebras we therefore have the
tensor product of the free associative algebra on the new letters
with the polynomial coalgebra on $x$.

Primitives in this tensor product split as primitives in the two
factors. To see this, project the coproduct onto the first factor
on the left and the second factor on the right, applying the
counit to the discarded factors. This recovers the original
element and on a primitive gives just the two pure components.
For the ordinary Lie subspace the same splitting holds with only
the line $kx$ on the polynomial side, by Jacobi and
$[x,y_i]=y_{i+1}$. The process terminates in bounded weight.
Expanding $y_i$ as the block $x^iy$ embeds the new words into
the old ones, omitting at least the word $x$ whenever the pivot
has admissible weight. On the polynomial side exactly the powers
$x^{p^j}$ survive in characteristic $p$. This gives the same
excess, without a choice of a Poincar\'e--Birkhoff--Witt basis.

\subsection{Coefficients in a number ring}
\begin{cor}\label{cor:units}
In Theorem~\ref{th:torsion} one may take $\mathcal O$ to be the
ring of integers of any number field and allow arbitrary units as
monomial coefficients. The square-free exponent conclusion holds
unchanged. For the statement at a prime above $p$, take $m\ge1$
annihilating the characters of the line stabilizers. The second
type can be needed only when $p\mid m$ and a primitive $p$th root
occurs in the ring. For $p=2$ the two types coincide.
\end{cor}
\begin{proof}
In each orbit of basis lines choose one basis vector and use a
translate of it as basis vector on each other line. This is a
diagonal change by units. Every new coefficient is a value of
the original line stabilizer character, since two transports to
the same line differ by a stabilizer element. These characters
have finite order. The restriction and transfer proof of
Theorem~\ref{th:torsion} now applies over each localized number
ring. Its only use of roots of unity is on elementary abelian
subgroups, where a nontrivial restriction itself provides a
primitive $p$th root. The finite generation and annihilation
by the group order are unchanged.
\end{proof}

\section{The small tables and the integral matrix}\label{sec:checks}
\subsection{Reading the multiplicities}
For a $p$-regular partition $\lambda$ of $t$, form the matrix $B$
of standard polytabloids in the row tabloid basis. Each column
is the signed sum over its column stabilizer. Let $W$ be the
matrix of \eqref{eq:dynkin} on tabloids. Write
\[
 d_\lambda=\dim D^\lambda,\qquad
 r_\lambda=\rank(\omega_t|D^\lambda).
\]
Over $\F_p$ these numbers are
\begin{equation}\label{eq:pairing}
 (d_\lambda,r_\lambda)=
 \big(\rank(B^{\mathsf T}B),\ \rank(B^{\mathsf T}WB)\big).
\end{equation}
Indeed the radical of the tabloid pairing on the Specht module
is the kernel of the map onto $D^\lambda$ \cite{J}. The second
matrix therefore reads the induced operator via a nondegenerate
pairing on the quotient. Extension of the field preserves both ranks.

Here are the complete lists. Each entry following a partition is
$(d_\lambda,r_\lambda)$. We retain the rows of rank zero since
they are needed to identify the labels.
\[
\begin{array}{c|rrrrrr}
(t,p)=(8,2)&(8)&(7,1)&(6,2)&(5,3)&(5,2,1)&(4,3,1)\\ \hline
 &(1,0)&(6,0)&(14,2)&(8,1)&(64,8)&(40,4)\\[4pt]
(t,p)=(5,5)&(5)&(4,1)&(3,2)&(3,1,1)&(2,2,1)&(2,1,1,1)\\ \hline
 &(1,0)&(3,0)&(5,1)&(3,1)&(5,1)&(1,0)
\end{array}
\]
\[
\begin{array}{rr|rr|rr|rr}
\multicolumn{8}{c}{(t,p)=(9,3)}\\[2pt]
 (9)&(1,0)&(6,3)&(41,5)&(5,2,2)&(35,4)&(4,3,1,1)&(27,3)\\
 (8,1)&(7,0)&(6,2,1)&(35,3)&(5,2,1,1)&(189,21)&(4,2,2,1)&(189,21)\\
 (7,2)&(27,3)&(5,4)&(1,0)&(4,4,1)&(7,1)&(3,3,2,1)&(41,4)\\
 (7,1,1)&(21,2)&(5,3,1)&(162,18)&(4,3,2)&(21,2)&(3,2,2,1,1)&(162,18)
\end{array}
\]
Read the last array down each pair of columns, from left to right.
The three lists give the contributions with vertex of order $p$.
In degree $p^d$ the other possible values of $t$ are
$1,p,\ldots,p^{d-2}$. Here those divisible by $p$ are $2,4$ or
$3$, with no projective labels. The transitive vertex contributes
one copy of one type. Thus for any complete decomposition the counts are
\begin{equation}\label{eq:three-counts}
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{|E|=p}&\multicolumn{2}{c}{\text{all nonprojective}}\\
 (n,p)&\text{copies}&\text{types}&\text{copies}&\text{types}\\ \hline
 (16,2)&15&4&16&5\\
 (25,5)&3&3&4&4\\
 (27,3)&105&13&106&14
\end{array}
\end{equation}
Within a stratum, the first count sums the ranks and the second
counts the positive ranks. Equality of labels is equivalent to
isomorphism of the summands there. Summands in different strata
cannot be isomorphic, since their vertex orders differ. In particular
the last column counts equivalence classes under module isomorphism,
even if the decomposition is given by an arbitrary complete family of
orthogonal primitive projectors.

\subsection{How to recover the names of simple modules}\label{subsec:names}
There is a second proof of the tables. It is useful when evaluating
the two large matrices in \eqref{eq:pairing} inside a proof checker
would be expensive. One can start with small matrices for adjacent
transpositions and forget how they were found. The issue is to
recover their labels. For instance, in characteristic three both
$(7,2)$ and $(4,3,1,1)$ have dimension $27$ and rank $3$.

Order the $p$-regular partitions $\lambda_1,\ldots,\lambda_b$ of $t$
in decreasing lexicographic order. For $\lambda$ let $a_\lambda$ be
the signed sum over the subgroup permuting letters within consecutive
blocks of lengths $\lambda'_1,\lambda'_2,\ldots$, the column heights.
\begin{prop}\label{prop:names}
Suppose $V_1,\ldots,V_b$ are pairwise nonisomorphic simple
$k\sym_t$-modules and $a_{\lambda_i}V_i\ne0$ for all $i$.
Then $V_i\simeq D^{\lambda_i}$ for every $i$.
\end{prop}
\begin{proof}
If $a_\lambda$ acts nontrivially on $D^\mu$, it acts nontrivially
on some $\mu$-tabloid, since the simple is a subquotient of the
tabloid module. Two letters of the same block in one row would
give cancellation in pairs under their transposition, also in
characteristic two. Thus the first $s$ rows together contain at most
\[
             \sum_j\min(s,\lambda'_j)=\sum_{j\le s}\lambda_j
\]
letters. Hence $\lambda$ dominates $\mu$. Writing
$V_i\simeq D^{\lambda_{f(i)}}$, we get $f(i)\ge i$.
The indices are distinct, so descending induction forces $f(i)=i$.
\end{proof}

Here are the certificates used to apply the proposition.
The adjacent matrices satisfy the Coxeter relations. For each
proposed rank $r$ of a $d$ by $d$ matrix $A$, the witnesses factor
$A$ through $J=\operatorname{diag}(I_r,0)$ and $J$ through $A$.
The two inequalities give equality. The tests include $\omega_t$
and the column operator $a=a_{\lambda_i}$, which has rank one on
the proposed module. For the latter one also exhibits an element
of the two-sided ideal generated by $a$ acting invertibly. This
proves simplicity. In fact, for a nonzero vector $x$ some $a(ux)$,
$u\in k\sym_t$, is nonzero, for otherwise the entire ideal kills
$x$. Thus $k\sym_t x$ contains the line $aV_i$, and so contains
the image of the invertible operator. These witnesses work over
every field of the stated characteristic.

To separate $i<j$ it suffices that the dimensions or ranks differ,
or that $a_{\lambda_j}$ vanish on $V_i$ while acting nontrivially
on $V_j$. Only the following pairs require the last test, with
the earlier row written first.
\[
\begin{array}{c|rl|rl}
(t,p)&\lambda_i&\lambda_j&\lambda_i&\lambda_j\\ \hline
(5,5)&(5)&(2,1,1,1)&(3,2)&(2,2,1)\\
(9,3)&(9)&(5,4)&(7,2)&(4,3,1,1)\\
     &(7,1,1)&(4,3,2)&(5,3,1)&(3,2,2,1,1)\\
     &(5,2,1,1)&(4,2,2,1)&&
\end{array}
\]
The test is directional. For example the five-dimensional modules
in the second list are separated by the operator with block lengths
$3,2$. No decomposition matrix is needed. In the formal argument
the partition enumeration is proved exhaustive, the column operators
are evaluated by successive signed insertions, and the resulting
identifications are transported back to \eqref{eq:pairing}. The
search for small matrices uses polytabloids, but its correctness is
not an assumption of this proof.

\subsection{A faithful character in degree six}\label{subsec:matrix-six}
We specify the integral matrix before computing its Smith form.
Use letters $0,\ldots,5$. Let $h$ add one modulo six and let
$H=\langle h\rangle$ act through the character $h\mapsto z$,
where $z$ is a primitive sixth root of unity. Use $c=h^{-1}$
as the last prefix rotation in \eqref{eq:dynkin}. These are
different uses of the cyclic group. Left multiplication by $h$
adds one to the values in a word. Right multiplication by $c$
moves the last letter to the front.

Represent $Hg$ by the unique word $w$ with first letter zero.
There are $120$ such words. For $2\le j\le6$, let $a$ be the
$j$th letter of $w$, counting positions from one. Rotate the
first $j$ letters one place to the right and subtract $a$ from
every letter modulo six, obtaining $w'$. The unnormalized word
represents $h^a w'$, so the right action sends $e_w$ to $z^a e_{w'}$.
In the integral basis $1,z$ the column matrix of $z$ is
\[
                  C=\begin{pmatrix}0&-1\\1&1\end{pmatrix},
                  \qquad z^2=z-1.
\]
Index the rows and columns by $(w,b)$ with $b=0,1$.
The only possibly nonzero block of the row move $R_j$ at $w$
has entries $(R_j)_{(w,b),(w',s)}=(C^a)_{sb}$.
In particular this block is $(C^a)^{\mathsf T}$. For example the
move with $j=2$ takes $012345$ to $051234$ with coefficient $z$.
The row for $b=1$ in that block is $(-1,1)$, as it records $z^2$.
We consider
\begin{equation}\label{eq:row-six}
             x\longmapsto xA,\qquad
             A=(I-R_2)(I-R_3)(I-R_4)(I-R_5)(I-R_6).
\end{equation}

\begin{prop}\label{prop:smith-six}
The complete Smith diagonal of \eqref{eq:row-six} consists, in
order, of $38$ ones, four twos, two sixes and $196$ zeros.
\end{prop}
\begin{proof}
Here is a short count avoiding a list of the $120$ words.
For $\ell\mid6$, the coset $Hg$ is fixed by right multiplication
by $c^\ell$ with coefficient $z^a$ precisely when
$gc^\ell g^{-1}=h^a$. For each possible value of $a$ in this
conjugacy equation there are $|C_{\sym_6}(c^\ell)|/6$ cosets.
For $\ell=1,2,3$ the centralizer orders are $6,18,48$,
and the possible exponents are $\{1,5\},\{2,4\},\{3\}$, respectively.
A shorter orbit of length $r\mid\ell$ with return exponent $b$
contributes $r$ fixed cosets of exponent $b\ell/r\bmod 6$.
Subtracting these contributions and dividing by $\ell$ gives
\[
\begin{array}{c|l|r|rr}
 &\text{return exponents}&\multicolumn{1}{c|}{\text{admissible}}&
 \multicolumn{2}{c}{\text{lost at}}\\
 \ell&\text{with repetitions}&a\equiv\ell\bmod 6&2&3\\ \hline
 1&1,5&1&1&1\\
 2&2,4&1&0&1\\
 3&3,3&2&2&0\\
 6&0\text{ eighteen times}&18&0&0\\ \hline
 & &22&3&2
\end{array}
\]
The primitive root in the admissibility test is $z$.
An admissible orbit is lost at $p$ when $p\mid 6/\ell$.
Theorem~\ref{th:monomial} gives rank $22$ over $\mathbb Q(z)$,
hence $44$ over $\mathbb Q$. Each loss at $2$ gives two
additive factors of order two and each loss at $3$ gives one
of order three. Thus the integral torsion is
\[
       (\Z/2)^6\oplus(\Z/3)^2
       \cong(\Z/2)^4\oplus(\Z/6)^2.
\]
This proves the claim, including $240-44$ zeros.
\end{proof}

The formal proof counts the actual return orbits by a certified
partition of the words. It then
applies the general monomial theorem. There are two integral
points worth making explicit. First, the trace pairing on $1,z$
has determinant $-3$. The square of the index in any containing
rank-two order divides $3$, so the index is one. Second, an
initial diagonalization over $\Z$ need not have positive entries
in divisibility order. The torsion is killed by six. Up to sign
each nonzero entry therefore divides six. There are six entries
divisible by two and two divisible by three. Each pair $2,3$ can be replaced by $1,6$ using B\'ezout's identity.
Reordering now gives the displayed list.
The formal conclusion gives integral isomorphisms $L,R$ with
$L(xA)=D(Rx)$ for every $x$, where $D$ is the specified diagonal.
It concerns the word matrix itself. Listing the normalized words
lexicographically merely orders its coordinates.

\subsection{Independent computations}\label{subsec:experiments}
The direct calculation of \eqref{eq:pairing} uses integral sparse
columns and modular elimination. For $t\le9$ the bound
$(t!)^2 2^{t-1}$ for the absolute sums in each pairing fits in
signed $64$-bit arithmetic. The check $W^2B=tWB$ is separate.

There is a direct check of all the directional tests as well.
On row tabloids the signed block sum is $T^{\mathsf T}T$.
Discard words with a repeated row in a block. For each remaining
orbit put in one row of $T$ the signs obtained by sorting each
block, with zero off the orbit. Indeed the surviving orbits are
free, and the sign of the unique move between two words is the
product of their two signs. For $i\le j$ we used the blocks of
$\lambda_j$ and the polytabloids of $\lambda_i$. The ranks of
$(TB)^{\mathsf T}TB$ are one in all $28$ diagonal tests and zero
in all $150$ strictly upper triangular tests.

For the Sylow examples one can enumerate free elementary abelian
subgroups by adding commuting elements of order $p$, requiring
all new nonidentity elements to be fixed-point-free.
The computation checks \eqref{eq:tri} against \eqref{eq:onestep}
for each conjugacy class.

The Smith tests form the right coset operators directly, replacing
a coefficient in $\Z[\mu_m]$ by its integral multiplication matrix.
They cover the $615$ pairs of a subgroup and a linear character for
$1\le n\le5$, before identifying conjugates, and one character of
each of the four possible orders for $C_6\le\sym_6$.
For the faithful example a separate calculation compares every
entry of the five moves and of their product in \eqref{eq:row-six}
with this general coset construction and checks $A^2=6A$.

For cohomology we used the tensor product of cyclic resolutions
and computed the integral Smith form of the differential into
degree $i$. Its cokernel has the same torsion as $H^i$, since
the quotient by $H^i$ embeds in a free module. With a nontrivial
character of order $p$, work over $\Z[\mu_p]$. The rank drop
at the residue field counts both types once, while the number
of integral elementary divisors $p$ counts the $(p)$ type
$p-1$ times and the $(1-\zeta_p)$ type once.
The $135$ tests use both affine simplex matrices and actual
Lie word matrices in degrees four and six. For example in
rank two at $p=3$, with a nontrivial twist, the pairs
$([z^i]F,[z^i]G)$ for $1\le i\le6$ are
\[
                 (1,0),(0,3),(1,1),(0,4),(1,2),(0,5).
\]
These calculations illustrate the formulas and are independent
of the proofs of the general theorems.
The full sets of $615$ character tests and $135$ cohomology
tests are script calculations. The six displayed pairs also follow
from the closed formulas of Section~\ref{sec:higher} and are
checked separately in Lean.

\clearpage
\section{What is verified and by which argument}\label{sec:verification}

The \href{https://hexagonmath.org/2612.12099v1}{first version}
and its
\href{https://github.com/AxelHu/lean-formalizations/tree/303c91fe3f6fb2375368de77a08d3046c250bd10/lie-modules}{original Lean companion}
remain available. The present companion uses Lean 4.37.1.
Its \texttt{checks/Reader.lean} prints the principal statements,
including the definitions behind the Green correspondence and the
numerical conclusions. The file \texttt{PROOF-GUIDE.md} gives a
section-by-section comparison, with the hypotheses of the formal
statements and links to their proofs. Several conclusions have two
proofs. We record the main differences here.

\paragraph{The comparison at the involution.}
The original formal argument for Proposition~\ref{prop:16}
took \eqref{eq:short}, with equivariance, as input.
Theorem~\ref{th:two-roots} supplies it directly. The formal
construction takes the kernel of $1+z$ modulo its image and
uses the coefficients in \eqref{eq:mirror}. It verifies the
normalizer action, multiplication and the scalar action on the
quotient. The conclusion about every projective complement is
independent of both the classification and the small tables.
The general flag comparison gives a second route to the same
local algebra. We make no assertion that the two choices of
isomorphism agree.

\paragraph{The classification.}
The formal statements use an arbitrary decomposition of the identity
into nonzero orthogonal primitive idempotents. Existence is proved.
The relative trace criterion is applied to the actual image modules.
The local comparison uses a graded matrix for a differential, with
a basis permuted by the relevant subgroup. Taking its submatrix on
fixed basis elements computes the termwise Brauer quotient. This
also explains the shared degree condition in Corollary~\ref{cor:mixed}.
The integral contraction in Section~\ref{sec:flags} includes the
case of comparable complements for the discarded flags. The global
identification uses path determinants over fields. The integral
unimodularity argument in the text and the separate integral
rooted-word basis account for the integral assertion.

The proof of Theorem~\ref{th:green} in Lean uses the fixed vectors
and the single Boolean complex described in
Section~\ref{subsec:alternative-green}. It gives the induced modules,
their multiplicities and the isomorphism tests. It does not rely on
a hypothesis supplying the correspondence or simple labels.
For Theorem~\ref{th:source} the formal result identifies the unique
full-vertex summand of the indicated tensor product. Passing to its
Dade class is by definition. The restriction formula is for actual
summands, including their conjugacy classes of vertices.

\paragraph{Lattices and cohomology.}
Section~\ref{sec:sections} uses the relative building join.
The formal calculation works on full flags with the missing-face
equations and compares them with augmented chains. It proves the
module statements used here, without proving the general homotopy
equivalence. For the lift it uses \eqref{eq:two-counts}. For the
norm identity it can instead average the trace on $p$-elements.
For Theorem~\ref{th:monomial} it uses the weighted descent identity
\eqref{eq:weighted-descent} in place of the induced character argument.
For positive cohomology the formal comparison is with the
inhomogeneous bar complex. The Young subgroup calculation eliminates
one letter at a time as described after Corollary~\ref{cor:young}.

\paragraph{Numerical conclusions.}
The projective multiplicity calculation uses the second proof of
Lemma~\ref{lem:rank}. The files prove the ranks in
\eqref{eq:pairing} through certificates for simple modules,
then count occurrences and take the quotient by module isomorphism
in \eqref{eq:three-counts}. In Proposition~\ref{prop:smith-six}
they count orbits on normalized words and transport a Smith basis
back to \eqref{eq:row-six}. Thus neither direct elimination on
polytabloids nor a call to a Smith form program is required
to certify these results. The independent experiments of
Section~\ref{subsec:experiments} are supplied separately.

\clearpage
\phantomsection

\end{document}